\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Sym}{\mathrm{S}}
\newcommand{\Sn}{\mathfrak{S}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\op}{\mathbin{\odot}}
\newcommand{\A}{A_{a,b}}
\newcommand{\B}{B_{a,b}}
\newcommand{\hcut}{h_a}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\ev}{\operatorname{ev}}

\begin{document}
\title[Modular symmetric powers and finite matrix groups]{Modular symmetric powers and finite matrix groups}
\author{Fereydoun Memarzanjany}
\date{January 1, 2027}
\begin{abstract}
Let $\mathrm{S}^d V$ be the ordinary symmetric power of a finite-dimensional vector space over a field $k$. Fix $a\ge2$ and put $h=\max\{a,(a-1)^2\}$. For $b\ge(a-1)^2$, canonical multiplication $\mathrm{S}^b(\mathrm{S}^a V)\to\mathrm{S}^a(\mathrm{S}^b V)$ is surjective in characteristic zero or $p>h$, even for $b\ge p$. It has a linear section over $\mathbb{Z}[1/h!]$. Duality gives a divided-power embedding. For $2\le a<p\le b$ in characteristic $p$, a reverse embedding of ordinary powers as rational general linear group modules exists exactly when $\dim V\le2$. In larger dimensions every such homomorphism kills a common nonzero vector. We bound denominators of equivariant sections over $\mathbb{Q}$. For fixed $\dim V\ge3$ in positive characteristic, reverse embeddings commuting with the ground-field matrices exist for arbitrarily large $b$ exactly when $k$ is finite. Then all sufficiently large $b$ work, including $b\ge245$ for $\mathrm{GL}_3(\mathbb{F}_3)$ at $a=2$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $V$ be a finite-dimensional vector space of dimension $n$ over a field $k$, or more generally a finitely generated free module of rank $n$ over a commutative ring $R$. Write $\Sym^d V = (V^{\otimes d})_{\Sn_d}$ for the degree-$d$ homogeneous piece of the symmetric algebra $\Sym(V)$, the coinvariants of coordinate permutation, and $\Gamma^d V = (V^{\otimes d})^{\Sn_d}$ for the submodule of symmetric tensors. Set
\[
  \A(V) = \Sym^a(\Sym^b V), \qquad \B(V) = \Sym^b(\Sym^a V).
\]
The two constructions arrange $ab$ letters in rectangles. One remembers an unordered collection of $a$ rows of length $b$, the other an unordered collection of $b$ columns of length $a$. In characteristic zero Foulkes' conjecture~\cite{Foulkes1950} predicts a $\GL(V)$-equivariant embedding $\A(V)\hookrightarrow\B(V)$ whenever $1\le a\le b$ \cite[Conjecture~2.10]{RaicuSamWeyman2022}. A canonical map goes from columns to rows. Over $\C$, surjectivity of this map suffices for the conjectured embedding by complete reducibility. The converse can fail even for $a=b$. At $a=b=5$ the spaces coincide but the canonical map can be singular~\cite[Theorem~6(b), arXiv version]{CheungIkenmeyerMkrtchyan2017}.

Its image has a geometric interpretation. Over $\C$ let $Y\subseteq\Sym^a(V^*)$ consist of products of $a$ linear forms. Pulling coordinate functions back along $(V^*)^a\to Y$ identifies $\C[Y]$ with the image of $\Sym(\Sym^a V)$ in $\bigoplus_{b\ge0}\Gamma^a(\Sym^b V)$. This latter ring is the normalization~\cite[Section~2, Theorem~2.3 and the discussion after Remark~2.9]{RaicuSamWeyman2022}. In degree $b$ the pullback is the multiplication below, with outer invariants identified with coinvariants. Brion proved eventual surjectivity~\cite[Section~1.3]{Brion1993} and gave an effective bound depending on $a$ and $\dim V$~\cite[Theorem~3.3, stated on p.~159]{Brion1997}. Over $\C$ OpenAI obtained the dimension-independent bound $b\ge a(a-1)$~\cite[Theorem~1]{OpenAIQuadratic2026}, answering the polynomial-bound question in~\cite[Problem~7.18, arXiv version]{Landsberg2015}. Sra proved the square bound $b\ge(a-1)^2$~\cite[Theorem~1.3 and Lemma~2.1]{Sra2026}. Peng reports stronger complex bounds, including $b\ge (a-1)^2-3$ with $b\ge a$~\cite[Theorems~1.1--1.2]{Peng2026}.

In positive characteristic, a surjection need not split equivariantly. The dual of an ordinary symmetric power is a divided power of the dual space. A further issue arises over finite fields, where equivariance under the ground-field matrices can permit more maps. We study all three issues for the same pair of spaces.

Whenever $a!$ is invertible in the base ring $R$ (with no condition on $b!$), averaging each inner degree-$a$ factor via $\Av_a(v_1 \cdots v_a) = (a!)^{-1} \sum_{\pi \in \Sn_a} v_{\pi(1)} \otimes \cdots \otimes v_{\pi(a)}$, multiplying the $b$ lifts componentwise inside the commutative algebra $(\Sym V)^{\otimes a}$, and projecting to outer coinvariants defines a natural $R$-linear map
\[
  \mu_{a,b,V} \colon \B(V) \longrightarrow \A(V).
\]
Equivalently, $\mu_{a,b,V}$ transports the integral multiplication $\Sym^b(\Gamma^a V) \to \Gamma^a(\Sym^b V)$ of Raicu, Sam, and Weyman~\cite[Section~2, after Remark~2.9]{RaicuSamWeyman2022} across the degree-$a$ averaging isomorphisms, avoiding any $b!$ denominator. Before stating our results, we fix the two equivariance requirements studied throughout.

\begin{definition}[Rational versus point-equivariant maps]\label{def:equivariance}
Let $V$ be a finite-dimensional vector space over a field $k$, and let $\GL_V$ denote the affine general linear group scheme over $k$ with $R$-points $\GL_V(R) = \mathrm{Aut}_R(V \otimes_k R)$ for every commutative $k$-algebra $R$.
\begin{enumerate}
\item A $k$-linear map $f \colon \A(V) \to \B(V)$ is \emph{rationally $\GL_V$-equivariant} (or a homomorphism of rational $\GL_V$-modules) if $(f \otimes \mathrm{id}_R) \circ g = g \circ (f \otimes \mathrm{id}_R)$ for every commutative $k$-algebra $R$ and every $g \in \GL_V(R)$, or equivalently if $f \otimes_k \mathrm{id}_{\bar{k}}$ commutes with $\GL_V(\bar{k})$ over an algebraic closure $\bar{k}$ of $k$.
\item A $k$-linear map $f \colon \A(V) \to \B(V)$ is \emph{$\GL_V(k)$-equivariant} (or \emph{point-equivariant}) if $f(g \cdot w) = g \cdot f(w)$ for every invertible linear transformation $g \in \GL_V(k)$ over the ground field $k$ itself.
\end{enumerate}
\end{definition}

When $k$ is infinite, or even when $k$ is finite with $|k| > ab$, point-equivariance implies rational $\GL_V$-equivariance (Proposition~\ref{prop:equivariance-compare}). When $k$ is finite and $ab \ge |k|$, point-equivariance can be strictly weaker (Proposition~\ref{prop:dickson}). In this setting extending scalars of a $k\GL_V(k)$-module keeps the finite group $\GL_V(k)$ fixed.

Our first theorem establishes dimension-independent surjectivity of $\mu_{a,b,V}$ at the square threshold $b \ge (a-1)^2$ in every characteristic $p > \max\{a, (a-1)^2\}$, including the modular regime $b \ge p$ where one cannot rely on spanning $\Sym^b V$ by pure powers.

\begin{theorem}[Uniform modular surjectivity]\label{thm:onto}
Let $a \ge 2$ and $b \ge (a-1)^2$ be integers, and set $\hcut = \max\{a, (a-1)^2\}$.
\begin{enumerate}
\item Over every field $k$ of characteristic zero or characteristic $p > \hcut$, and for every finite-dimensional $k$-vector space $V$, the canonical multiplication map $\mu_{a,b,V} \colon \B(V) \to \A(V)$ is surjective.
\item Over $\Z[1/\hcut!]$, and hence over every commutative $\Z[1/\hcut!]$-algebra $R$, the map $\mu_{a,b,V}$ is surjective and admits an $R$-linear right inverse for every finitely generated free module $V$.
\end{enumerate}
\end{theorem}

Notice that $\hcut = (a-1)^2$ for every $a \ge 3$, whereas at $a = 2$ one has $(a-1)^2 = 1 < 2 = a$, so $\hcut = 2$ ensures that averaging is defined while allowing the boundary degree $(a,b) = (2,1)$, for which $\mu_{2,1,V}$ is the identity on $\Sym^2 V$. Adapting the binary factorization and slot-induction strategy of~\cite[Section~4]{OpenAIQuadratic2026} and the block-shift numerics of~\cite[Lemma~2.1]{Sra2026}, our proof replaces high-degree differentiation by a subset-incidence argument (Lemma~\ref{lem:incidence}) that keeps lists of length~$b$ multilinear and bounds all inverted factorials by $\hcut!$.

Dualizing Theorem~\ref{thm:onto} on $V^*$ immediately separates divided powers from ordinary symmetric powers.

\begin{corollary}[Divided-power embedding]\label{cor:divided}
Let $a \ge 2$, $b \ge (a-1)^2$, and $\hcut = \max\{a, (a-1)^2\}$. Over every commutative $\Z[1/\hcut!]$-algebra $R$ and for every finitely generated free $R$-module $V$, dualizing $\mu_{a,b,V^*}$ yields functorial $\GL_V$-equivariant injections
\[
  \Gamma^a(\Gamma^b V) \hookrightarrow \Gamma^b(\Gamma^a V) \qquad \text{and} \qquad \Sym^a(\Gamma^b V) \hookrightarrow \Gamma^b(\Sym^a V),
\]
each admitting an $R$-linear left inverse.
\end{corollary}

For ordinary powers, the existence of an embedding depends on the dimension. The following obstruction applies even outside the surjectivity range.

\begin{theorem}[Dimension threshold for rational reverse maps]\label{thm:reverse}
Let $k$ be a field of characteristic $p > 0$, let $2 \le a < p \le b$ be integers, and let $V$ be a $k$-vector space of finite dimension $n$. An injective homomorphism $\A(V) \hookrightarrow \B(V)$ of rational $\GL_V$-modules exists if and only if $n \le 2$. When $n \le 2$, $\mu_{a,b,V}$ is an isomorphism over $k$. When $n \ge 3$, every rational $\GL_V$-module homomorphism $\A(V) \to \B(V)$ annihilates the nonzero vector $U_p \in \A(V)$ defined in~\eqref{eq:marker}.
\end{theorem}

The binary isomorphism ($n = 2$, $a < p$) is the ordinary-power range of modular Hermite reciprocity, for which McDowell and Wildon~\cite[p.~4, Corollary~1.5 and Section~5]{McDowellWildon2021} credit Kouwenhoven. Our proof for $n \ge 3$ tracks a single marked variable $z$ across $b$ columns of length~$a$, with a separate derivation argument at the prime endpoint $b = p$ (Lemma~\ref{lem:mark}). Corollary~\ref{cor:power} extends the vanishing of $U_q$ to all prime powers $q = p^e$ satisfying $2 \le a \le q < b$ without requiring $a < p$.

Although Theorem~\ref{thm:onto}(2) provides a linear section without an equivariance requirement of $\mu_{a,b,V}$ over the fixed localization $\Z[1/\hcut!]$ independent of $b$, for fixed $a$ and $n\ge3$ the denominators of equivariant sections over $\Q$ involve arbitrarily large primes as $b$ grows.

\begin{theorem}[Prime-power denominators of rational equivariant sections]\label{thm:denom}
Let $a \ge 2$ and $b \ge a$ be integers, let $V_{\Q} = \Q^n$ with standard lattice $V_{\Z} = \Z^n$, and suppose $\sigma \colon \A(V_{\Q}) \to \B(V_{\Q})$ is a $\GL_n(\Q)$-equivariant linear right inverse of $\mu_{a,b,V_{\Q}}$. If $D > 0$ is an integer such that $D\sigma$ maps $\A(V_{\Z})$ into $\B(V_{\Z})$ with respect to the ordinary monomial bases, then for every prime $p$ satisfying $a < p \le b$,
\begin{align}
  v_p(D) &\ge \lfloor \log_p b \rfloor &&\text{if } n \ge 3, \label{eq:denom-dim3}\\
  v_p(D) &\ge (a-1)\, v_p(b!) &&\text{if } n \ge ab. \label{eq:denom-dimab}
\end{align}
\end{theorem}

Proposition~\ref{prop:rational-section} supplies such sections for $b \ge (a-1)^2$. For fixed $a$ and prime $p>a$, the bound in~\eqref{eq:denom-dim3} grows without limit with $b$ in each fixed dimension $n\ge3$. The stronger bound~\eqref{eq:denom-dimab} requires $n\ge ab$. In the squarefree multidegree for $n \ge ab$, Proposition~\ref{prop:sets} also shows that when $b \ge p > \hcut$, the transpose of the Black--List transversality matrix~\cite[p.~111]{BlackList1989} gives an $\Sn_{ab}$-equivariant injection from row partitions into column partitions, while Giannelli's direct-summand obstruction~\cite[p.~16]{Giannelli2014} prevents any $\Sn_{ab}$-equivariant splitting whenever $2 \le a < p \le b$.

We then turn to point-equivariant maps for $\GL_n(k)$ over finite fields. Here the order of quantifiers between the dimension $n$ and the inner degree $b$ is decisive. Write $c(u)=\lceil(b-p)/u\rceil+(a-1)\lceil b/u\rceil$. At fixed $2 \le a < p \le b$ and sufficiently large dimension ($n \ge p + c(p-2)$ over $\F_p$, or $n \ge 2 + c(p-1)$ when $|k| > p$, both implied by $n \ge ab$), Theorem~\ref{thm:kernel} proves that even $\GL_n(k)$-equivariant maps $\A(V) \to \B(V)$ must annihilate the entire ideal multiple $K = I_b \op \Sym^{a-1}(\Sym^b V)$ generated by $p$-th powers $v^p R \in \Sym^b V$. In small dimension ($n = 3$, $k = \F_p$ for odd $p$, $a = p-1$, $b = p$), Proposition~\ref{prop:dickson} constructs a singular $\GL_3(\F_p)$-equivariant map via plane binary Dickson invariants that does not kill $U_p$. When instead $n \ge 3$ and $a \ge 2$ are held fixed and $b$ grows, point-equivariant embeddings detect finiteness of the ground field.

\begin{theorem}[Detecting finite fields by point-equivariant embeddings]\label{thm:finite-field}
Let $k$ be a field of characteristic $p > 0$, fix integers $n \ge 3$ and $a \ge 2$, set $V = k^n$, and let $r = p^{\max\{1, \lceil \log_p a \rceil\}}$ be the least positive power of $p$ with $r \ge a$. The following conditions are equivalent.
\begin{enumerate}
\item The field $k$ is finite.
\item For every sufficiently large integer $b$, there exists a $\GL_n(k)$-equivariant $k$-linear injection $\A(V) \hookrightarrow \B(V)$.
\item There exist $\GL_n(k)$-equivariant $k$-linear injections $\A(V) \hookrightarrow \B(V)$ for arbitrarily large integers $b$.
\item There exists an integer $b > r$ admitting a $\GL_n(k)$-equivariant $k$-linear injection $\A(V) \hookrightarrow \B(V)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:finite-field} holds for all $a \ge 2$, including $a \ge p$ where averaging is unavailable, and requires neither functoriality nor a splitting of multiplication. Over $k = \F_q$, Theorem~\ref{thm:bound} gives explicit sufficient inequalities at each degree $b \ge t$ by constructing a degree-$L$ projective-orbit separator over $\F_{q^{n+1}}$, interpolating copies of a central-character projective-injective module $P_{\chi_b}$ (compare the asymptotic projective-summand theory of Bleher and Chinburg~\cite[Definition~1.8 and Theorem~1.9]{BleherChinburg2005}), and descending from a finite field extension via restriction of scalars, Krull--Schmidt, and socle comparison~\cite[Corollaries~8.5.3 and~11.1.7]{WebbRepBook}. Specializing the sharper $p > a$ criterion to $V = \F_3^3$ and $a = 2$ yields an explicit threshold.

\begin{corollary}[Explicit $\GL_3(\F_3)$ embedding range]\label{cor:gl3f3}
For $V = \F_3^3$ and every integer $b \ge 245$, there exists a $\GL_3(\F_3)$-equivariant $\F_3$-linear injection $\Sym^2(\Sym^b V) \hookrightarrow \Sym^b(\Sym^2 V)$.
\end{corollary}

At $b = 3$ for $V = \F_3^3$ and $a = 2$, an exhaustive linear-algebraic computation (Proposition~\ref{prop:gl3f3-b3}) shows that $\Hom_{\F_3 \GL_3(\F_3)}(\Sym^2(\Sym^3 V), \Sym^3(\Sym^2 V))$ has dimension~$3$ and its $27$ maps attain maximum rank~$40$ on a $55$-dimensional source, so no point-equivariant injection exists at $b = 3$. We leave $4 \le b \le 244$, optimal stabilization degrees and the general characteristic-zero conjecture unresolved here (Section~\ref{sec:checks}).

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the project and requested the consolidation and review of the arguments. The mathematical research and writing used the following AI tools.

\emph{OpenAI GPT-6.3 Astra} produced the earlier arguments and drafts on modular multiplication, marked columns, kernel bounds, Dickson invariants, set partitions and denominators. It developed the finite-group comparison by orbit interpolation and descent, including the bound in Corollary~\ref{cor:gl3f3}, and wrote the three original Python programs. Sections~\ref{sec:prelim}--\ref{sec:partitions-denom} develop those arguments. Section~\ref{sec:surjectivity} adapts the complex proofs of OpenAI and Sra cited there.

\emph{Google Gemini 4 Carbon} combined the two drafts, expanded the proofs, checked arguments and references, and reran the programs with Python~3.12.3. Its additions include the detailed equivariance comparison in Proposition~\ref{prop:equivariance-compare}, the interpolation modulo a subspace in Lemma~\ref{lem:ff-interp} and the inner product argument in Proposition~\ref{prop:rational-section}.

A separate \emph{OpenAI GPT-6.3 Astra} review of the combined draft checked the mathematics, literature and computations and produced this revision. It corrected the dimension estimate in the proof of Theorem~\ref{thm:kernel}, clarified the hypotheses of Lemma~\ref{lem:orbit-interp}, compared the claims with their cited sources and supplied additional exact Python tests.

\subsection*{Scope of computational and formal verification}
All infinite-family theorems and corollaries in Sections~\ref{sec:prelim}--\ref{sec:partitions-denom} are proved in prose, using standard algebraic results cited below. Their proofs are independent of the finite rank computations. Only Proposition~\ref{prop:gl3f3-b3}---the determination that $\Hom_{\F_3 \GL_3(\F_3)}(A_{2,3}(\F_3^3), B_{2,3}(\F_3^3))$ has dimension~$3$ and maximum rank~$40 < 55$---is a finite exhaustive calculation, verified independently by both a symmetry-reduced $150$-variable linear system and an uncompressed $3\,080$-variable linear system on three generators of $\GL_3(\F_3)$. Section~\ref{sec:checks} documents these calculations and auxiliary finite sanity controls, which require only the Python~3.10+ standard library. The inputs and an algorithm to reproduce the complete enumeration are given there. The scripts and run logs are retained with the private review materials. No public code archive is claimed.

We supply no Lean proofs of the results of this paper. OpenAI's archived Lean~4 formalization (\texttt{OAI.Problem346.\allowbreak canonical\_\allowbreak foulkes\_\allowbreak howe\_\allowbreak surjective} in the \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/RepresentationTheory/FoulkesHowe/Stabilization.lean}{source archive} accompanying~\cite{OpenAIQuadratic2026}) treats only complex vector spaces at the threshold $b \ge a(a-1)$ and was inspected solely for scope comparison without local replay. Peng also reports Lean proofs for some complex bounds~\cite[Introduction and Appendix~B]{Peng2026}. These external results supply historical context only.

\section{Ordinary and divided powers, multiplication, and equivariance}\label{sec:prelim}

Throughout this section, let $R$ be a commutative ring with identity and let $V$ be a finitely generated free $R$-module of rank $n \ge 0$ with ordered basis $(e_1, \dots, e_n)$. Within nested plethysms we write juxtaposition $v_1 \cdots v_d$ for multiplication in an inner symmetric power and $\op$ for multiplication in an outer symmetric power.

For each integer $d \ge 0$, the ordinary symmetric power $\Sym^d V = (V^{\otimes d})_{\Sn_d}$ is free over $R$ with basis the monomials $e^\alpha = e_1^{\alpha_1} \cdots e_n^{\alpha_n}$ indexed by compositions $\alpha = (\alpha_1, \dots, \alpha_n) \in \Z_{\ge 0}^n$ of total degree $|\alpha| = \alpha_1 + \cdots + \alpha_n = d$ (for $n = 0$, $\Sym^0(0) = R$ and $\Sym^d(0) = 0$ for $d \ge 1$). The divided power $\Gamma^d V = (V^{\otimes d})^{\Sn_d}$ is the submodule of $\Sn_d$-invariant tensors in $V^{\otimes d}$. It is likewise free of the same rank, with basis the orbit sums
\[
  e^{(\alpha)} = \sum_{(i_1, \dots, i_d) \in I(\alpha)} e_{i_1} \otimes \cdots \otimes e_{i_d},
\]
where $I(\alpha) \subseteq \{1, \dots, n\}^d$ consists of the $\frac{d!}{\alpha_1! \cdots \alpha_n!}$ tuples in which each index $r$ occurs $\alpha_r$ times.

\begin{lemma}[Duality and averaging between $\Sym^d$ and $\Gamma^d$]\label{lem:duality}
Let $V$ be a finitely generated free $R$-module and $d \ge 0$.
\begin{enumerate}
\item The tensor contraction $\langle \varphi_1 \otimes \cdots \otimes \varphi_d,\, v_1 \otimes \cdots \otimes v_d \rangle = \prod_{j=1}^d \varphi_j(v_j)$ descends to natural $\GL_V$-equivariant $R$-module isomorphisms
\[
  (\Sym^d V)^* \cong \Gamma^d(V^*) \qquad \text{and} \qquad (\Gamma^d V)^* \cong \Sym^d(V^*),
\]
where $g \in \GL_V(R)$ acts contragrediently on $V^*$ by $(g \cdot \varphi)(v) = \varphi(g^{-1} v)$.
\item Let $q_d \colon V^{\otimes d} \twoheadrightarrow \Sym^d V$ be the coinvariant quotient and $\Sigma_d \colon \Sym^d V \to \Gamma^d V$ the symmetrization $\Sigma_d(v_1 \cdots v_d) = \sum_{\pi \in \Sn_d} v_{\pi(1)} \otimes \cdots \otimes v_{\pi(d)}$. Then $q_d(\Sigma_d(w)) = d!\, w$ for all $w \in \Sym^d V$ and $\Sigma_d(q_d(z)) = d!\, z$ for all $z \in \Gamma^d V$. In particular, whenever $d! \in R^\times$, the averaging map $\Av_d = (d!)^{-1} \Sigma_d \colon \Sym^d V \xrightarrow{\sim} \Gamma^d V$ is an isomorphism with inverse $q_d|_{\Gamma^d V}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if $(e_1^*, \dots, e_n^*)$ is the dual basis of $V^*$, pairing the orbit sum $(e^*)^{(\beta)} \in \Gamma^d(V^*)$ with any representative tensor $e_{i_1} \otimes \cdots \otimes e_{i_d}$ of $e^\alpha \in \Sym^d V$ selects at most one tuple $(j_1, \dots, j_d) = (i_1, \dots, i_d)$ in $I(\beta)$, giving $\langle (e^*)^{(\beta)}, e^\alpha \rangle = \delta_{\beta, \alpha}$ over $\Z$ without scalar denominators. Hence $\{(e^*)^{(\beta)}\}$ is the exact dual basis to $\{e^\alpha\}$, establishing $(\Sym^d V)^* \cong \Gamma^d(V^*)$. Replacing $V$ by $V^*$ and using $(V^*)^* \cong V$ yields $(\Gamma^d V)^* \cong \Sym^d(V^*)$. Contragredient $\GL_V$-equivariance and functoriality in $R$ follow because $\langle g \cdot \varphi, g v \rangle = \langle \varphi, v \rangle$.

For~(2), $q_d(\Sigma_d(v_1 \cdots v_d)) = \sum_{\pi \in \Sn_d} v_{\pi(1)} \cdots v_{\pi(d)} = d!\, v_1 \cdots v_d$, while for $z \in (V^{\otimes d})^{\Sn_d}$ one has $\Sigma_d(q_d(z)) = \sum_{\pi \in \Sn_d} \pi \cdot z = d!\, z$. Dividing by $d!$ when $d! \in R^\times$ proves the final assertion.
\end{proof}

When $d!$ fails to be a unit, $q_d$ need not give an isomorphism. Over a field $k$ of characteristic $p$ with $\dim_k V = 2$ and $d = p$, pure $p$-th powers $(c_1 e_1 + c_2 e_2)^p = c_1^p e_1^p + c_2^p e_2^p$ span only the $2$-dimensional subspace $\langle e_1^p, e_2^p \rangle_k$ of the $(p+1)$-dimensional module $\Sym^p V$, which equals the image of $q_p|_{\Gamma^p V}$ since $q_p(e^{(p,0)}) = e_1^p$, $q_p(e^{(0,p)}) = e_2^p$, and $q_p(e^{(j, p-j)}) = \binom{p}{j} e_1^j e_2^{p-j} = 0$ for $1 \le j \le p-1$. In fact the two rational $\GL_V$-modules in this example are nonisomorphic. After extension to $\bar{k}$, any isomorphism would carry the weight-$(p,0)$ line to its counterpart. The orbit of $e_1^{\otimes p}$ spans $\Gamma^p V_{\bar{k}}$ by extracting coefficients of $(e_1+t e_2)^{\otimes p}$ over the infinite field, whereas the orbit of $e_1^p$ spans only two dimensions.

Now let $a, b \ge 0$ be integers. Over any $R$, componentwise multiplication in the commutative ring $(\Sym V)^{\otimes a}$ maps $b$-tuples in $\Gamma^a V = (V^{\otimes a})^{\Sn_a}$ symmetrically into $\bigl((\Sym^b V)^{\otimes a}\bigr)^{\Sn_a} = \Gamma^a(\Sym^b V)$ and hence induces an $R$-linear map $\tilde{\mu}_{a,b,V} \colon \Sym^b(\Gamma^a V) \to \Gamma^a(\Sym^b V)$~\cite[Section~2]{RaicuSamWeyman2022}. Whenever $a! \in R^\times$ (with no assumption on $b!$), composing with $\Sym^b(\Av_a)$ on the source and $q_a|_{\Gamma^a(\Sym^b V)}$ on the target yields the canonical Foulkes--Howe multiplication map $\mu_{a,b,V} = q_a \circ \tilde{\mu}_{a,b,V} \circ \Sym^b(\Av_a) \colon \B(V) \to \A(V)$, given explicitly on monomials by
\begin{equation}\label{eq:mu-def}
  \mu_{a,b,V}\Bigl(\bigodot_{j=1}^b (v_{j,1} \cdots v_{j,a})\Bigr)
  = (a!)^{-b} \sum_{\sigma_1, \dots, \sigma_b \in \Sn_a}
    \bigodot_{i=1}^a \Bigl(\prod_{j=1}^b v_{j, \sigma_j(i)}\Bigr).
\end{equation}
Because every step in~\eqref{eq:mu-def} is functorial for arbitrary $R$-linear maps $V \to W$ and commutes with ring extensions $R \to R'$, $\mu_{a,b,V}$ is a morphism of polynomial $\GL_V$-representations (and indeed of $\End_V$-representations). Evaluated on an outer product of pure $a$-th powers, $\Av_a(v_j^a) = v_j^{\otimes a}$ gives
\begin{equation}\label{eq:mu-powers}
  \mu_{a,b,V}(v_1^a \op \cdots \op v_b^a) = (v_1 \cdots v_b)^{\op a}.
\end{equation}

We conclude this section by recording the precise relationship between the two equivariance conditions of Definition~\ref{def:equivariance}.

\begin{proposition}[Comparison of rational and point equivariance]\label{prop:equivariance-compare}
Let $V$ be an $n$-dimensional vector space over a field $k$, and let $a, b \ge 0$ be integers.
\begin{enumerate}
\item A $k$-linear map $f \colon \A(V) \to \B(V)$ is rationally $\GL_V$-equivariant if and only if $f \otimes_k \mathrm{id}_{\bar{k}}$ commutes with every endomorphism $T \in \End_{\bar{k}}(V \otimes_k \bar{k})$. Moreover, for every field extension $K/k$, scalar extension induces an isomorphism
\[
  \Hom_{\GL_V}(\A(V), \B(V)) \otimes_k K \xrightarrow{\;\sim\;} \Hom_{\GL_{V_K}}(\A(V_K), \B(V_K)).
\]
\item If $|k| > ab$ (in particular, whenever $k$ is infinite), every $\GL_V(k)$-equivariant $k$-linear map $f \colon \A(V) \to \B(V)$ is rationally $\GL_V$-equivariant.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a basis $(e_1, \dots, e_n)$ of $V$. In the resulting monomial bases of $\A(V)$ and $\B(V)$, the induced actions of a matrix $X = (X_{rs}) \in R^{n \times n}$ are homogeneous polynomials in $\{X_{rs}\}$ of total degree $ab$ with coefficients in the prime subfield of $k$. Thus $f$ is rationally $\GL_V$-equivariant if and only if the polynomial $\Delta_f(X) = (f \otimes \mathrm{id}) \circ \A(X) - \B(X) \circ (f \otimes \mathrm{id})$ vanishes in $k[X_{rs}, (\det X)^{-1}]$. Because $\det X$ is a nonzerodivisor in the polynomial domain $\bar{k}[X_{rs}]$ and $\bar{k}$ is infinite, vanishing of $\Delta_f$ on $\GL_n(\bar{k})$ is equivalent to vanishing of $\Delta_f \cdot \det X$ on $\bar{k}^{n \times n}$, hence to $\Delta_f = 0$ as a formal polynomial in $k[X_{rs}]$, which in turn means commutation with all $T \in \End_R(V \otimes_k R)$ and all $T \in \End_{\bar{k}}(V_{\bar{k}})$. Equating every monomial coefficient of $\Delta_f(X) = 0$ cuts out $\Hom_{\GL_V}(\A(V), \B(V))$ inside $\Hom_k(\A(V), \B(V))$ by homogeneous $k$-linear equations, which commute with any field extension $K/k$. This proves~(1).

For~(2), assume $|k| > ab$ and let $f \colon \A(V) \to \B(V)$ commute with $\GL_n(k)$. Set $f_{\bar{k}} = f \otimes_k \mathrm{id}_{\bar{k}}$. If $n = 0$, $\GL_0$ is trivial. If $n = 1$, every $g = (\lambda) \in \GL_1(\bar{k})$ acts on both $\A(V_{\bar{k}})$ and $\B(V_{\bar{k}})$ as multiplication by $\lambda^{ab}$, with which every linear map commutes. Suppose now that $n \ge 2$. For each pair $1 \le r \neq s \le n$ and $t \in \bar{k}$, let $x_{rs}(t) = I_n + t E_{rs} \in \SL_n(\bar{k})$ be the elementary transvection sending $e_s \mapsto e_s + t e_r$. As a function of $t$, $P_{rs}(t) = f_{\bar{k}} \circ \A(x_{rs}(t)) - \B(x_{rs}(t)) \circ f_{\bar{k}}$ is a univariate polynomial of degree at most $ab$ vanishing for every $t \in k$. Since $|k| > ab$, $P_{rs}(t) = 0$ identically on $\bar{k}$. Because $\{x_{rs}(t) : r \neq s,\ t \in \bar{k}\}$ generates $\SL_n(\bar{k})$ by Gaussian elimination, $f_{\bar{k}}$ commutes with $\SL_n(\bar{k})$. Furthermore, every scalar matrix $\lambda I_n$ ($\lambda \in \bar{k}^\times$) acts on both homogeneous degree-$ab$ spaces by $\lambda^{ab}$ and thus commutes with $f_{\bar{k}}$. For any $g \in \GL_n(\bar{k})$, choose $\lambda \in \bar{k}^\times$ with $\lambda^n = \det g$. Then $g = (\lambda I_n)(\lambda^{-1} g)$ with $\lambda^{-1} g \in \SL_n(\bar{k})$, so $f_{\bar{k}}$ commutes with $\GL_n(\bar{k})$. Part~(1) now shows that $f$ is rationally $\GL_V$-equivariant.
\end{proof}

\section{Bounded-factorial polarization and uniform modular surjectivity}\label{sec:surjectivity}

Over $\C$, the quadratic stabilization proofs of~\cite[Sections~3--4]{OpenAIQuadratic2026} and~\cite[Lemma~2.1]{Sra2026} differentiate pure powers $t^b$ and $v_i^b$, introducing scalar factors $b!/(b-k)!$ and spanning $\Sym^b V$ by pure $b$-th powers, steps that can fail when $\mathrm{char}(k) = p \le b$. To eliminate all factorials above $\hcut!$, we keep degree-$b$ products in multilinear form and replace differential injectivity by the full-rank range of a subset-inclusion system (compare Wilson~\cite[pp.~609--610]{Wilson1990}).

\begin{lemma}[Coinciding arguments]\label{lem:incidence}
Let $k$ be a field, let $V$ be a $k$-vector space, and let $d, e \ge 0$ and $s \ge 1$ be integers such that $d \ge e + s$ and $(e+s)!$ is invertible in $k$. Let
\[
  H \colon V^d \times V^e \longrightarrow k
\]
be a multilinear form that is separately symmetric in its first $d$ arguments and in its last $e$ arguments. If
\[
  H(u_1, \dots, u_{d-s}, \underbrace{v, \dots, v}_{s};\, \underbrace{v, \dots, v}_{e}) = 0
\]
for all $u_1, \dots, u_{d-s}, v \in V$, then $H = 0$.
\end{lemma}

\begin{proof}
Fix an arbitrary tuple $(w_1, \dots, w_{d+e}) \in V^{d+e}$. By separate symmetry of $H$ in its two blocks of sizes $d$ and $e$, for each $e$-element subset $I \subseteq \{1, \dots, d+e\}$ the evaluation
\[
  f(I) = H\bigl((w_i)_{i \notin I};\, (w_j)_{j \in I}\bigr)
\]
is independent of how the $d$ indices outside $I$ and the $e$ indices inside $I$ are ordered. It suffices to show that $f(I) = 0$ for every $e$-subset $I$, as taking $I = \{d+1, \dots, d+e\}$ gives $H(w_1, \dots, w_d;\, w_{d+1}, \dots, w_{d+e}) = 0$.

Let $C \subseteq \{1, \dots, d+e\}$ be any subset of cardinality $|C| = e + s$ (which exists because $e + s \le d \le d + e$), and enumerate $\{1, \dots, d+e\} \setminus C = \{r_1, \dots, r_{d-s}\}$. For every subset $J \subseteq C$, applying the hypothesis with $u_m = w_{r_m}$ ($1 \le m \le d-s$) and $v = \sum_{c \in J} w_c$ gives
\[
  P(J) \coloneqq H\Bigl(w_{r_1}, \dots, w_{r_{d-s}}, \underbrace{\sum_{c \in J} w_c, \dots, \sum_{c \in J} w_c}_{s};\, \underbrace{\sum_{c \in J} w_c, \dots, \sum_{c \in J} w_c}_{e}\Bigr) = 0.
\]
Expanding $P(J)$ by multilinearity across the $s + e$ summed slots yields a sum over all maps $\sigma \colon \{1, \dots, s+e\} \to J$. In the alternating inclusion-exclusion sum $\sum_{J \subseteq C} (-1)^{|C| - |J|} P(J)$, any map $\sigma \colon \{1, \dots, s+e\} \to C$ omitting at least one element $c_0 \in C$ cancels between $J$ and $J \triangle \{c_0\}$. Only bijections $\sigma \colon \{1, \dots, s+e\} \xrightarrow{\sim} C$ survive, each with weight~$1$ at $J = C$. Grouping these $(e+s)!$ bijections according to the $e$-subset $I = \sigma(\{s+1, \dots, s+e\}) \subseteq C$ (for which $s!\, e!$ bijections induce the same partition $C = (C \setminus I) \sqcup I$) yields
\[
  s!\, e! \sum_{I \subseteq C,\ |I| = e} f(I) = 0.
\]
Because $s!\, e!$ divides $(e+s)! \in k^\times$, we obtain $\sum_{I \subseteq C, |I| = e} f(I) = 0$ for every $(e+s)$-subset $C \subseteq \{1, \dots, d+e\}$.

We prove by induction on $e \ge 0$ that these equations force $f(I) = 0$ for all $e$-subsets $I$. For $e = 0$, choosing any $s$-subset $C$ gives the single term $f(\emptyset) = 0$. Now let $e \ge 1$ and assume the claim holds for $e - 1$ whenever $d' \ge (e-1) + s$ (noting $((e-1)+s)! \mid (e+s)!$). Pick any two distinct indices $i \neq j$ in $\{1, \dots, d+e\}$ and put $\Omega = \{1, \dots, d+e\} \setminus \{i, j\}$, so $|\Omega| = (d-1) + (e-1)$ with $d - 1 \ge (e-1) + s$. For every $((e-1)+s)$-subset $U \subseteq \Omega$, subtracting the equation for $C_2 = U \cup \{j\}$ from that for $C_1 = U \cup \{i\}$ cancels the terms $I \subseteq U$ and leaves
\[
  \sum_{J \subseteq U,\ |J| = e-1} \bigl(f(J \cup \{i\}) - f(J \cup \{j\})\bigr) = 0.
\]
By the induction hypothesis applied to $J \mapsto f(J \cup \{i\}) - f(J \cup \{j\})$ on $\Omega$, we have $f(J \cup \{i\}) = f(J \cup \{j\})$ whenever $i, j \notin J$. Single-element exchanges connect all $e$-subsets of $\{1, \dots, d+e\}$, so $f(I) = c_0$ is constant. Then $\binom{e+s}{e} c_0 = 0$. Since $\binom{e+s}{e} e!\, s! = (e+s)! \in k^\times$, $\binom{e+s}{e}$ is a unit in $k$, giving $c_0 = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onto}]
For~(1), surjectivity of a $k$-linear map is invariant under field extension, so we may assume $k = \bar{k}$ is algebraically closed. Since $p > \hcut \ge a$ (or $\mathrm{char}(k) = 0$), $a!$ is invertible in $k$. By the degree-$a$ polarization identity
\[
  a!\, u_1 \cdots u_a = \sum_{J \subseteq \{1, \dots, a\}} (-1)^{a - |J|} \Bigl(\sum_{j \in J} u_j\Bigr)^a,
\]
pure $a$-th powers $v^a$ span $\Sym^a V$, and therefore products $v_1^a \op \cdots \op v_b^a$ span $\B(V)$. By~\eqref{eq:mu-powers}, $\operatorname{im}(\mu_{a,b,V})$ is spanned by $\{P^{\op a} : P = v_1 \cdots v_b \in \Sym^b V\}$. By the universal property of coinvariants, linear functionals $\lambda \in \A(V)^*$ correspond bijectively to symmetric $a$-linear forms $T \colon (\Sym^b V)^a \to k$ via $T(w_1, \dots, w_a) = \lambda(w_1 \op \cdots \op w_a)$, and $\lambda$ vanishes on $\operatorname{im}(\mu_{a,b,V})$ if and only if $T(P, \dots, P) = 0$ for every product $P$ of $b$ vectors in $V$ (with $P = 1 \in \Sym^0 V = k$ when $b = 0$).

We prove by induction on $a \ge 1$ that for all $b \ge 0$ when $a = 1$, and for all $b \ge (a-1)^2$ when $a \ge 2$ and $\mathrm{char}(k) = 0$ or $p > \hcut$, any symmetric $a$-linear form $T$ on $\Sym^b V$ vanishing on $(P, \dots, P)$ for all products $P$ of $b$ vectors satisfies $T = 0$. When $a = 1$, products of $b$ vectors span $\Sym^b V$ for every $b \ge 0$, so linearity immediately gives $T = 0$.

Now let $a \ge 2$ and set $r = a - 1 \ge 1$ and $m = b - r \ge b - (a-1) \ge (a-1)(a-2) \ge 0$. Write $(W)^{[s]}$ for an argument $W$ repeated in $s$ slots of $T$.

\smallskip\noindent
\emph{Step 1. Binary factorization.}
Let $Q = y_1 \cdots y_m \in \Sym^m V$ be any product of $m$ vectors (with $Q = 1$ if $m = 0$). For any $x, t \in V$ and $c \in k$, the homogeneous binary form $X^r + c Y^r \in k[X, Y]$ factors over the algebraically closed field $k$ into $r$ linear forms $\prod_{l=1}^r (\alpha_l X + \beta_l Y)$, so $(x^r + c t^r) Q = \prod_{l=1}^r (\alpha_l x + \beta_l t) \cdot Q$ is a product of $r + m = b$ vectors in $V$. Expanding the polynomial $c \mapsto T\bigl(((x^r + c t^r) Q)^{[a]}\bigr) = 0$ over the infinite field $k$, the coefficient of $c^1$ gives $a\, T\bigl((x^r Q)^{[r]},\, t^r Q\bigr) = 0$. Since $a \le \hcut < p$ (or $\mathrm{char}(k) = 0$), $a \in k^\times$, so $T\bigl((x^r Q)^{[r]},\, t^r Q\bigr) = 0$. Polarizing $t \mapsto t^r$ in degree $r = a - 1$ (using $r! \mid a! \in k^\times$) yields
\begin{equation}\label{eq:binary-split}
  T\bigl((x^r Q)^{[r]},\, t_1 \cdots t_r Q\bigr) = 0 \qquad \text{for all } x, t_1, \dots, t_r \in V.
\end{equation}

\smallskip\noindent
\emph{Step 2. Freeing the last slot.}
We prove by induction on $j \in \{0, 1, \dots, m\}$ that
\[
  T\bigl((x^r y_1 \cdots y_m)^{[r]},\, w_1 \cdots w_{r+j}\, y_{j+1} \cdots y_m\bigr) = 0
\]
for all $x, y_1, \dots, y_m, w_1, \dots, w_{r+j} \in V$. The base case $j = 0$ is~\eqref{eq:binary-split} (and if $m = 0$, i.e., $(a,b) = (2,1)$, this already covers $j = m$). Suppose the identity holds for some $0 \le j < m$. Fix $x$ and $y_1, \dots, y_j, y_{j+2}, \dots, y_m \in V$, put $Q' = y_1 \cdots y_j y_{j+2} \cdots y_m$ and $R_j = y_{j+2} \cdots y_m$, and define $H \colon V^{r+j+1} \times V^r \to k$ by
\[
  H(w_1, \dots, w_{r+j+1};\, z_1, \dots, z_r) = T\bigl(x^r Q' z_1, \dots, x^r Q' z_r,\, w_1 \cdots w_{r+j+1} R_j\bigr).
\]
Then $H$ is multilinear, symmetric in $(w_1, \dots, w_{r+j+1})$ by commutativity in $\Sym V$, and symmetric in $(z_1, \dots, z_r)$ because permuting the $z_l$ permutes the first $r$ slots of the symmetric form $T$. Whenever $w_{r+j+1} = z_1 = \dots = z_r = v$, the value of $H$ vanishes by the stage-$j$ identity with $y_{j+1} = v$. Here $d = r + j + 1 \ge r + 1 = e + s$ with $e = r$, $s = 1$, and $(e+s)! = a! \in k^\times$. Lemma~\ref{lem:incidence} therefore gives $H = 0$. Setting $z_1 = \dots = z_r = y_{j+1}$ completes stage $j + 1$. At $j = m$, since products $w_1 \cdots w_b$ span $\Sym^b V$, linearity in the last slot yields $T\bigl((x^r Q)^{[r]},\, Z\bigr) = 0$ for all $x \in V$, all products $Q$ of $m$ vectors, and all $Z \in \Sym^b V$.

\smallskip\noindent
\emph{Step 3. Slot induction.}
For fixed $x \in V$ and $Z \in \Sym^b V$, the symmetric $r$-linear form $(Q_1, \dots, Q_r) \mapsto T(x^r Q_1, \dots, x^r Q_r, Z)$ on $\Sym^m V$ vanishes on $(Q, \dots, Q)$ for every product $Q$ of $m$ vectors. If $r = 1$ ($a = 2$), the $a = 1$ case applies for every $m = b - 1 \ge 0$. If $r \ge 2$ ($a \ge 3$), then $m = b - r \ge r^2 - r = r(r-1) \ge (r-1)^2$ and $\hcut = r^2 > \max\{r, (r-1)^2\} = h_r$, so the induction hypothesis on $a$ applies at $(r, m)$. In both cases we obtain
\[
  T(x^r Q_1, \dots, x^r Q_r, Z) = 0 \qquad \text{for all } x \in V,\ Q_1, \dots, Q_r \in \Sym^m V,\ Z \in \Sym^b V.
\]

\smallskip\noindent
\emph{Step 4. Removing the $x^r$ multipliers.}
We prove by descending induction on $i \in \{r, r-1, \dots, 0\}$ that
\[
  T(x^r Q_1, \dots, x^r Q_i,\, Z_{i+1}, \dots, Z_r, Z) = 0
\]
for all $x \in V$, $Q_1, \dots, Q_i \in \Sym^m V$, and $Z_{i+1}, \dots, Z_r, Z \in \Sym^b V$. The case $i = r$ is Step~3. Assume the identity holds for some $1 \le i \le r$, fix $Q_1, \dots, Q_{i-1} \in \Sym^m V$ and $Z_{i+1}, \dots, Z_r, Z \in \Sym^b V$, put $e = (i-1)r$, and consider the following form, omitting the entire first list of products if $i=1$
\[
  \begin{aligned}
    H_0(w_1, \dots, w_b;\, z_1, \dots, z_e)
    = T\Bigl(&\Bigl(\prod_{l=1}^r z_l\Bigr) Q_1, \dots, \Bigl(\prod_{l=(i-2)r+1}^{(i-1)r} z_l\Bigr) Q_{i-1},\\
             &w_1 \cdots w_b,\, Z_{i+1}, \dots, Z_r, Z\Bigr).
  \end{aligned}
\]
Since $e = (i-1)r < ir \le r^2 \le \hcut$, $e!$ is invertible in $k$, so we may symmetrize the second list by setting
\[
  H(w_1, \dots, w_b;\, z_1, \dots, z_e) = \frac{1}{e!} \sum_{\sigma \in \Sn_e} H_0(w_1, \dots, w_b;\, z_{\sigma(1)}, \dots, z_{\sigma(e)}).
\]
Now $H \colon V^b \times V^e \to k$ is multilinear and separately symmetric. When the last $s = r$ entries of $(w_1, \dots, w_b)$ and all $e$ entries of $(z_1, \dots, z_e)$ coincide at $v \in V$, every summand in the average equals
\[
  T\bigl(v^r Q_1, \dots, v^r Q_{i-1},\, v^r(w_1 \cdots w_{b-r}),\, Z_{i+1}, \dots, Z_r, Z\bigr) = 0
\]
by the stage-$i$ identity (as $b - r = m$). Here $e + s = ir \le r^2 = (a-1)^2 \le b = d$ and $(e+s)! = (ir)! \mid \hcut! \in k^\times$. Lemma~\ref{lem:incidence} implies $H = 0$. Evaluating on the diagonal $z_1 = \dots = z_e = x$, where all $e!$ summands of $H$ agree with $H_0$, and spanning $\Sym^b V$ by products $w_1 \cdots w_b$ establishes stage $i - 1$ after permuting slots of $T$. At $i = 0$ we obtain $T = 0$, proving~(1).

\smallskip\noindent
\emph{Step 5. Integral localization.}
Let $R_0 = \Z[1/\hcut!]$ and let $V$ be a finitely generated free $R_0$-module. Since $a \le \hcut$, $a! \in R_0^\times$, so $\mu_{a,b,V} \colon \B(V) \to \A(V)$ is defined over $R_0$ and its cokernel $C$ is a finitely generated $R_0$-module. Every maximal ideal $\mathfrak{m}$ of $R_0$ has the form $p R_0$ for a prime $p > \hcut$, with residue field $\kappa(\mathfrak{m}) \cong \F_p$. Right exactness of tensor products and base-change compatibility of $\mu_{a,b,-}$ give $C \otimes_{R_0} \kappa(\mathfrak{m}) \cong \operatorname{coker}(\mu_{a,b, V \otimes_{R_0} \kappa(\mathfrak{m})}) = 0$ by~(1). By Nakayama's lemma, $C_{\mathfrak{m}} = 0$ for every maximal ideal $\mathfrak{m}$ of $R_0$, whence $C = 0$ and $\mu_{a,b,V}$ is surjective over $R_0$. Because $\A(V)$ is a free $R_0$-module, $\mu_{a,b,V}$ admits an $R_0$-linear right inverse $\sigma_0$, and base change along $R_0 \to R$ preserves both surjectivity and $\sigma_0 \otimes_{R_0} \mathrm{id}_R$ for any commutative $R_0$-algebra $R$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:divided}]
Apply Theorem~\ref{thm:onto}(2) to the dual finite free $R$-module $V^*$. The $\GL_V$-equivariant surjection $\mu_{a,b,V^*} \colon \Sym^b(\Sym^a(V^*)) \twoheadrightarrow \Sym^a(\Sym^b(V^*))$ admits an $R$-linear right inverse $\sigma_0$. Taking $R$-linear duals produces a functorial $\GL_V$-equivariant injection $(\mu_{a,b,V^*})^* \colon (\Sym^a(\Sym^b(V^*)))^* \hookrightarrow (\Sym^b(\Sym^a(V^*)))^*$ with $R$-linear left inverse $\sigma_0^*$. Iterating Lemma~\ref{lem:duality}(1) together with $(V^*)^* \cong V$ identifies the source naturally with $\Gamma^a(\Gamma^b V)$ and the target with $\Gamma^b(\Gamma^a V)$. Because $a \le \hcut$ ensures $a! \in R^\times$, Lemma~\ref{lem:duality}(2) identifies both occurrences of $\Gamma^a$ naturally with $\Sym^a$, yielding the second injection $\Sym^a(\Gamma^b V) \hookrightarrow \Gamma^b(\Sym^a V)$.
\end{proof}

\section{One marked variable and the dimension-three obstruction}\label{sec:marked}

Let $k$ be a field of characteristic $p > 0$. We first verify the low-dimensional isomorphism in Theorem~\ref{thm:reverse} when $n = \dim_k V \le 2$, $b\ge1$ and $2 \le a < p$. Since $a < p$, $a! \in k^\times$, so $\mu_{a,b,V} \colon \B(V) \to \A(V)$ is a homomorphism of rational $\GL_V$-modules for every $b\ge 1$. For $n = 0$ and $b \ge 1$, both spaces are $0$. For $n = 1$ with $V = k e_1$, $\mu_{a,b,V}((e_1^a)^{\op b}) = (e_1^b)^{\op a}$ is an isomorphism of $1$-dimensional spaces. For $n = 2$, every degree-$b$ binary form $P \in \Sym^b(V_{\bar{k}})$ splits over $\bar{k}$ into a product $v_1 \cdots v_b$ of $b$ vectors, so~\eqref{eq:mu-powers} places $P^{\op a}$ in $\operatorname{im}(\mu_{a,b,V_{\bar{k}}})$ for every $P \in \Sym^b(V_{\bar{k}})$. Because $a! \in \bar{k}^\times$, polarization in the outer degree~$a$ spans $\A(V_{\bar{k}})$ by $\{P^{\op a}\}$, proving that $\mu_{a,b,V_{\bar{k}}}$ is surjective. Since
\[
  \begin{aligned}
    \dim_k \B(k^2) &= \binom{(a+1) + b - 1}{b} = \binom{a+b}{a}\\
                   &= \binom{(b+1) + a - 1}{a} = \dim_k \A(k^2),
  \end{aligned}
\]
$\mu_{a,b,V}$ is an isomorphism over $k$ itself, recovering the ordinary-power range of modular Hermite reciprocity~\cite[Corollary~1.5]{McDowellWildon2021}.

Now assume $n \ge 3$, fix three distinct basis vectors $x, y, z$ in a basis $(x, y, z, e_4, \dots, e_n)$ of $V$, and write $Y = y^b \in \Sym^b V$. For integers $2 \le a \le q \le b$, define
\begin{equation}\label{eq:marker}
  U_q = \begin{cases}
    x^q \op (y^{b-1} z) \op Y^{\op(a-2)}, & b = q,\\[3pt]
    (x^q y^{b-q-1} z) \op Y^{\op(a-1)}\\
    \quad{} - (x^q y^{b-q}) \op (y^{b-1} z) \op Y^{\op(a-2)}, & b > q,
  \end{cases}
\end{equation}
where $Y^{\op 0} = 1$ represents the empty outer factor when $a = 2$. At $b = q$, $U_q$ is a single basis monomial of $\A(V)$. For $b > q$, the two displayed outer monomials are distinct basis elements of $\A(V)$ because the unique inner factor containing $z$ has $x$-degree $q > 0$ in the first term and $x$-degree~$0$ in the second. Thus $U_q \neq 0$ in $\A(V)$, and its $(x, y, z, e_4, \dots, e_n)$-multidegree is $(q, ab - q - 1, 1, 0, \dots, 0)$.

For $t \in \bar{k}$, let $\tau_t \in \GL(V_{\bar{k}})$ send $x \mapsto x + t z$ while fixing the remaining $n - 1$ basis vectors, and write $\tau_t(w) = \sum_{j \ge 0} t^j E_j(w)$ for the induced operators $E_j$ on $\A(V_{\bar{k}})$ and $\B(V_{\bar{k}})$. Let $L \in \End_k(V)$ send $z \mapsto y$ and fix $x, y, e_4, \dots, e_n$. Note that $L$ is the specialization at $u = 0$ of the invertible family $L_u(z) = u z + y$ ($u \in \bar{k}^\times$).

\begin{lemma}[Elimination of mixed marked columns]\label{lem:mark}
Assume $\mathrm{char}(k) = p > 0$, $n \ge 3$, and $2 \le a \le q \le b$, where $q = p^e$ for an integer $e \ge 1$. Let $W \in \B(V_{\bar{k}})$ be homogeneous of $(x, y, z, e_4, \dots, e_n)$-weight $(q, ab - q - 1, 1, 0, \dots, 0)$, and suppose $E_j(W) = 0$ for all $1 \le j < q$.
\begin{enumerate}
\item Every basis monomial occurring in $W$ has its unique copy of $z$ in a column equal to $y^{a-1} z$. On the span of such monomials, the operator $L$ is injective.
\item If $a < p = q = b$, then $W = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
View each basis monomial $M$ of $\B(V_{\bar{k}})$ in weight $(q, ab - q - 1, 1, 0, \dots, 0)$ as an unordered multiset of $b$ degree-$a$ columns in $\{x, y, z\}$. Since the total $z$-degree is~$1$, $z$ lies in a single column $C_* = x^i y^{a-1-i} z$ of $M$, where $0 \le i \le a - 1$. Suppose some monomial $M$ in the support of $W$ has $i \ge 1$. Because $1 \le i \le a - 1 < a \le q$, the hypothesis $E_i(W) = 0$ applies. Let $N$ be the monomial obtained from $M$ by replacing $C_*$ with $\widetilde{C}_* = y^{a-1-i} z^{i+1}$. Under $E_i$, which replaces $i$ copies of $x$ across the $b$ columns of a weight-$(q, ab - q - 1, 1)$ monomial $M'$ by $i$ copies of $z$, a term can contain $i + 1$ copies of $z$ in one column only if all $i$ new copies of $z$ land inside the unique $z$-bearing column $x^{i'} y^{a-1-i'} z$ of $M'$, producing $x^{i'-i} y^{a-1-i'} z^{i+1}$. Equating this column with $\widetilde{C}_* = y^{a-1-i} z^{i+1}$ forces $i' - i = 0$, so $M' = M$ is the unique basis predecessor of $N$ under $E_i$, with multiplier $\binom{i}{i} = 1$. Thus the coefficient of $M$ in $W$ must be zero, proving the first claim of~(1). Writing $W = (y^{a-1} z) \op G$ with $G \in \Sym^{b-1}(\Sym^a(\bar{k} x \oplus \bar{k} y))$, we have $L(W) = y^a \op G$. Since $\Sym(\Sym^a V_{\bar{k}})$ is a polynomial domain in the inner monomials and $y^a \neq 0$, multiplication by $y^a$ is injective, proving~(1).

For~(2), let $a < p = q = b$ and factor $W = (y^{a-1} z) \op G$ where $G \in \Sym^{p-1}(\Sym^a(\bar{k} x \oplus \bar{k} y))$ has $(x, y)$-weight $(p, (p-1)a - p)$. Because $\tau_t$ acts by algebra automorphisms on $\Sym(\Sym^a V_{\bar{k}})$, its linear coefficient $E_1$ is a $\bar{k}$-derivation satisfying $E_1(y^{a-1} z) = 0$. From $0 = E_1(W) = (y^{a-1} z) \op E_1(G)$ in the polynomial domain $\Sym(\Sym^a V_{\bar{k}})$, we obtain $E_1(G) = 0$. Put $C_i = x^i y^{a-i}$ ($0 \le i \le a$) and $Z_i = x^{i-1} y^{a-i} z$ ($1 \le i \le a$), which are $2a + 1$ algebraically independent variables in $\Sym(\Sym^a V_{\bar{k}})$ with $E_1(C_0) = 0$ and $E_1(C_i) = i Z_i$ ($1 \le i \le a$). By the chain rule on $G \in \bar{k}[C_0, C_1, \dots, C_a]$,
\begin{equation}\label{eq:endpoint-deriv}
  0 = E_1(G) = \sum_{i=1}^a i\, Z_i \op \frac{\partial G}{\partial C_i}.
\end{equation}
Linear independence of $Z_1, \dots, Z_a$ over $\bar{k}[C_0, \dots, C_a]$ and invertibility of $1 \le i \le a < p$ in $\bar{k}$ give $\partial G / \partial C_i = 0$ for every $1 \le i \le a$. Consequently each exponent of $C_1, \dots, C_a$ in $G$ is divisible by~$p$, hence zero because $G$ has total outer degree $p - 1 < p$. Thus $G \in \bar{k}\, C_0^{\op(p-1)}$ has $x$-degree~$0$, incompatible with its required $x$-degree $p > 0$ unless $G = 0$, whence $W = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reverse}]
The existence of a rational $\GL_V$-isomorphism for $n \le 2$ was proved at the start of this section. Now suppose $n \ge 3$ and let $f \colon \A(V) \to \B(V)$ be any homomorphism of rational $\GL_V$-modules. Set $f_{\bar{k}} = f \otimes_k \mathrm{id}_{\bar{k}}$. By Proposition~\ref{prop:equivariance-compare}(1), $f_{\bar{k}}$ preserves diagonal torus weights and commutes with $\tau_t$ ($t \in \bar{k}$), hence with every $E_j$, as well as with $L$. Take $q = p$ in~\eqref{eq:marker}. Because $x$ appears in each term of $U_p$ solely through $x^p$ and $(x + t z)^p = x^p + t^p z^p$ in characteristic~$p$, we have $E_j(U_p) = 0$ for all $1 \le j < p$, and hence $E_j(f_{\bar{k}}(U_p)) = 0$ for $1 \le j < p$. If $b = p$, Lemma~\ref{lem:mark}(2) yields $f_{\bar{k}}(U_p) = 0$ directly. If $b > p$, then $L(U_p) = (x^p y^{b-p}) \op Y^{\op(a-1)} - (x^p y^{b-p}) \op Y \op Y^{\op(a-2)} = 0$, so $L(f_{\bar{k}}(U_p)) = 0$, and Lemma~\ref{lem:mark}(1) again forces $f_{\bar{k}}(U_p) = 0$. Since $U_p \in \A(V) \setminus \{0\}$ is already defined over $k$ and $\A(V) \hookrightarrow \A(V_{\bar{k}})$, it follows that $f(U_p) = 0$.
\end{proof}

\begin{corollary}[Prime-power obstruction]\label{cor:power}
Let $k$ be a field of characteristic $p > 0$, let $\dim_k V = n \ge 3$, and let $2 \le a \le q < b$, where $q = p^e$ ($e \ge 1$) is a positive power of~$p$. Then every homomorphism $f \colon \A(V) \to \B(V)$ of rational $\GL_V$-modules satisfies $f(U_q) = 0$.
\end{corollary}

\begin{proof}
In characteristic~$p$, $(x + t z)^q = x^q + t^q z^q$ implies $E_j(U_q) = 0$ for $1 \le j < q$, and $b > q$ gives $L(U_q) = 0$. Lemma~\ref{lem:mark}(1) applies for all $2 \le a \le q$ and yields $f_{\bar{k}}(U_q) = 0$, hence $f(U_q) = 0$.
\end{proof}

\begin{remark}[Sharpness at the endpoint $b = q$]\label{rem:endpoint-sharp}
Corollary~\ref{cor:power} holds even when $a \ge p$, where $a!$ vanishes in $k$ and the averaging construction is unavailable. However, Lemma~\ref{lem:mark}(2) cannot be extended mechanically to $b = q$ when either $a = p$ or $q = p^e$ is composite ($e \ge 2$). At $a = b = q = p$, $\A(V) = \B(V)$ and the identity map is a rational $\GL_V$-automorphism not killing $U_p$. At $p = 2$, $a = 3$, and $b = q = 4$, the nonzero basis element $W = (y^2 z) \op (x^2 y)^{\op 2} \op y^3 \in B_{3,4}(V)$ has weight $(4, 7, 1, 0, \dots, 0)$ and satisfies $\tau_t(W) = W + t^4 (y^2 z) \op (z^2 y)^{\op 2} \op y^3$, so $E_1(W) = E_2(W) = E_3(W) = 0$. This last witness concerns the coefficient test alone. It does not give a homomorphism carrying $U_4$ to $W$.
\end{remark}

\section{Forced kernels at fixed degree and Dickson exceptions}\label{sec:kernel-dickson}

We next strengthen the single-vector vanishing of Theorem~\ref{thm:reverse} to a large submodule $K \subseteq \A(V)$ whenever the dimension $n = \dim_k V$ is large relative to $a$ and $b$, including maps that commute only with the finite group $\GL_n(k)$, and contrast this with a small-field exception in dimension three. Unlike rational $\GL_V$-modules, a $k\GL_n(k)$-module map cannot simply be extended to $\GL_n(\bar{k})$. We interpolate over linearly independent tuples in $V$. Compare the tensor-space argument of Benson and Doty~\cite[proof of Theorem~2.1]{BensonDoty}.

\begin{lemma}[Finite-field tuple interpolation and weight preservation]\label{lem:ff-interp}
Let $k$ be a field, let $V$ and $W$ be finite-dimensional $k$-vector spaces with $\dim_k V = n$, and let $D \ge 0$ be an integer, with $D \le |k| - 2$ when $k$ is finite.
\begin{enumerate}
\item Let $U \subseteq V$ be a subspace and $0 \le m \le \dim_k(V/U)$. If $F \colon V^m \to W$ is a polynomial map of degree at most $D$ in each individual slot $w_j$ ($1 \le j \le m$) such that $F(w_1, \dots, w_m) = 0$ whenever the cosets $w_1 + U, \dots, w_m + U$ are linearly independent in $V/U$, then $F = 0$ on $V^m$.
\item Suppose $k$ is finite and $f \colon \A(V) \to \B(V)$ is a $\GL_n(k)$-equivariant $k$-linear map. Relative to a basis $(e_1, \dots, e_n)$ of $V$, if an input monomial $M \in \A(V)$ has weight $(\alpha_1, \dots, \alpha_n)$ satisfying $\alpha_r \le |k| - 2$ for every $1 \le r \le n$, then every monomial occurring in $f(M)$ has the exact same weight $(\alpha_1, \dots, \alpha_n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), we argue by descending induction on $s = \dim_k\bigl((U + \langle w_1, \dots, w_m \rangle_k)/U\bigr) \in \{0, \dots, m\}$. If $s = m$, the cosets are linearly independent in $V/U$ and $F(w_1, \dots, w_m) = 0$ by hypothesis. If $s < m$, choose an index $j$ such that $w_j \in U + \langle w_i : i \neq j \rangle_k$, and pick $z \in V \setminus (U + \langle w_1, \dots, w_m \rangle_k)$, which exists since $s < m \le \dim_k(V/U)$. For every nonzero scalar $t \in k^\times$, replacing $w_j$ by $w_j + t z$ enlarges $U + \langle w_1, \dots, w_m \rangle_k$ to $(U + \langle w_1, \dots, w_m \rangle_k) \oplus k z$, raising the quotient rank to $s + 1$. By the induction hypothesis, the univariate polynomial $g(t) = F(w_1, \dots, w_j + t z, \dots, w_m)$ of degree at most $D$ vanishes for every $t \in k^\times$. When $k$ is infinite, or when $k$ is finite and $D \le |k| - 2 < |k| - 1 = |k^\times|$, this forces $g = 0$ identically, hence $F(w_1, \dots, w_m) = g(0) = 0$.

For~(2), scaling $e_r \mapsto \lambda e_r$ ($\lambda \in k^\times$) while fixing the other $n - 1$ basis vectors shows that every monomial of weight $(\beta_1, \dots, \beta_n)$ in $f(M)$ satisfies $\lambda^{\beta_r} = \lambda^{\alpha_r}$ for all $\lambda \in k^\times$, so $\beta_r \equiv \alpha_r \pmod{|k| - 1}$. Since $0 \le \alpha_r \le |k| - 2 < |k| - 1$, $\alpha_r$ is the least nonnegative representative of its residue class modulo $|k| - 1$, whence $\beta_r \ge \alpha_r$ for every $1 \le r \le n$. Because $\sum_{r=1}^n \beta_r = ab = \sum_{r=1}^n \alpha_r$, equality $\beta_r = \alpha_r$ holds for all~$r$.
\end{proof}

Assume $\mathrm{char}(k) = p > 0$ and $2 \le a < p \le b$ (so in particular $p \ge 3$). Let $I_b \subseteq \Sym^b V$ be the subspace spanned by $\{v^p R : v \in V,\ R \in \Sym^{b-p} V\}$. By the Frobenius identity $(\sum c_r e_r)^p = \sum c_r^p e_r^p$, in any fixed basis of $V$ the subspace $I_b$ is spanned by all degree-$b$ monomials having at least one exponent $\ge p$. Set
\[
  K = I_b \op \Sym^{a-1}(\Sym^b V) \subseteq \A(V), \qquad
  c(u) = \left\lceil \frac{b-p}{u} \right\rceil + (a-1)\left\lceil \frac{b}{u} \right\rceil \quad (u \ge 1).
\]

\begin{theorem}[Forced kernel and truncated rank ceiling]\label{thm:kernel}
Let $k$ be a field of characteristic $p$, let $2 \le a < p \le b$ be integers, and let $\dim_k V = n$. Every $k$-linear map $f \colon \A(V) \to \B(V)$ satisfying either
\begin{enumerate}
\item rational $\GL_V$-equivariance (or $\GL_n(k)$-equivariance with $|k| > p$) and $n \ge 2 + c(p-1)$, or
\item $\GL_n(\F_p)$-equivariance over $k = \F_p$ and $n \ge p + c(p-2)$
\end{enumerate}
annihilates $K$. Both dimension bounds hold whenever $n \ge ab$. Consequently, $f$ factors through $\Sym^a(\Sym^b V / I_b)$ and has rank at most $\binom{N + a - 1}{a}$, where $N = [t^b](1 + t + \cdots + t^{p-1})^n$.
\end{theorem}

\begin{proof}
Since $\lceil m/u\rceil\le m$ for integers $m\ge0$ and $u\ge1$, we have
\[
  2+c(p-1)<p+c(p-2)\le p+(b-p)+(a-1)b=ab .
\]
The strict inequality uses $p>2$ and $c(p-1)\le c(p-2)$. This includes $b=p$, with zero blocks in the remainder of the first row.

For a fixed block bound $u \in \{p-1, p-2\}$, partition the $b - p$ remaining linear factors of $v^p R_1$ and the $b$ linear factors of each of the other $a - 1$ rows $R_2, \dots, R_a$ into $c = c(u)$ blocks of lengths $1 \le d_\nu \le u$ ($1 \le \nu \le c$). Since $d_\nu \le p - 1 < p$, $d_\nu! \in k^\times$, so degree-$d_\nu$ polarization spans each block by pure powers $u_\nu^{d_\nu}$. Thus $K$ is spanned by expressions
\[
  \Phi(v;\, u_1, \dots, u_c) = \Bigl(v^p \prod_{\nu \in S_1} u_\nu^{d_\nu}\Bigr) \op \bigodot_{l=2}^a \Bigl(\prod_{\nu \in S_l} u_\nu^{d_\nu}\Bigr)
\]
for partitions $S_1 \sqcup \cdots \sqcup S_a = \{1, \dots, c\}$ and $v, u_1, \dots, u_c \in V$.

In case~(1), if $f$ is rationally $\GL_V$-equivariant we may replace $k$ by $\bar{k}$ so $k$ is infinite. If $k$ is finite with $|k| > p$, then $|k| \ge p^2$, so the individual slot degrees $p$ and $d_\nu \le p - 1$ are at most $p \le p^2 - 2 \le |k| - 2$. By Lemma~\ref{lem:ff-interp}(1) with $U = 0$ and $m = 1 + c(p-1) \le n - 1$, it suffices to show $W \coloneqq f(\Phi(x;\, u_1, \dots, u_c)) = 0$ when $(x, u_1, \dots, u_c, z)$ are $2 + c(p-1)$ distinct elements of a basis of $V$. By Lemma~\ref{lem:ff-interp}(2) (or rational torus action), $W$ has exact weight $p$ on $x$, $d_\nu \le p - 1$ on each $u_\nu$, and $0$ on $z$ and all remaining basis vectors. Under $\tau_t \colon x \mapsto x + t z$ ($t \in k$), $\tau_t(\Phi) = \Phi + t^p \Phi(z;\, u_1, \dots, u_c)$, whereas $\tau_t(W) = \sum_{j=0}^p t^j E_j(W)$ has $t$-degree at most $p < |k|$. Equating coefficients of $t^1$ gives $E_1(W) = 0$. Suppose $W \neq 0$, and pick a basis monomial $M$ in the support of $W$ containing a column $C$ with $r$ copies of $x$ ($1 \le r \le a < p$) and column multiplicity $m \ge 1$ in $M$. Because $z$ is absent from $W$, replacing one $x$ in $C$ by $z$ produces a monomial in $E_1(W)$ whose unique $z$-bearing column identifies its unique predecessor $M$, with multiplier $m r$. From $E_1(W) = 0$ and $r \in k^\times$ we get $p \mid m$, so $m \ge p$. Total $x$-degree~$p$ then forces $m = p$ and $r = 1$. Since $a \ge 2$, the column $C$ also contains some block vector $u_\nu$, giving $u_\nu$ total degree at least $m = p > d_\nu$ in $M$, a contradiction. Thus $W = 0$.

In case~(2), $k = \F_p$ ($p \ge 3$) and $u = p - 2 \ge 1$. Replace $v^p$ in $\Phi$ by $x_1 \cdots x_p$ to form $\Psi(x_1, \dots, x_p;\, u_1, \dots, u_c)$. Fix any linearly independent tuple $(u_1, \dots, u_c) \in V^c$ ($c = c(p-2) \le n - p$), set $U = \langle u_1, \dots, u_c \rangle_{\F_p}$, and extend to a basis $(e_1, \dots, e_p, u_1, \dots, u_c, \dots)$ of $V$. In $\Psi(e_1, \dots, e_p;\, u_1, \dots, u_c)$, all positive exponents are $1$ or $d_\nu \le p - 2 = |k| - 2$, so Lemma~\ref{lem:ff-interp}(2) preserves the exact weight. The $p$-cycle $g \in \GL_n(\F_p)$ permuting $(e_1, \dots, e_p)$ cyclically and fixing all other basis vectors fixes $\Psi(e_1, \dots, e_p;\, u_1, \dots, u_c)$ and therefore fixes its image under $f$. Suppose $g$ fixes a target basis monomial $M$ of this weight. The unique column $C$ of $M$ containing $e_1$ cannot satisfy $g(C) = C$ because $\deg C = a < p$, so its $g$-orbit consists of $p$ distinct columns in $M$, each containing at least one of the $p$ letters $e_j$. Their total multiplicity is $p$, so each column contains exactly one. The remaining $a-1\ge1$ letters in each column are identical across the orbit, forcing some $u_\nu$ to have degree $\ge p > d_\nu$. Thus $f(\Psi(e_1, \dots, e_p;\, u_1, \dots, u_c))$ is a sum of length-$p$ cyclic orbit sums $\sum_{s} \lambda_s \sum_{r=0}^{p-1} M_s(e_{1+r}, \dots, e_{p+r};\, u_1, \dots, u_c)$ (indices of $e$ mod~$p$). Define $F_U \colon V^p \to \B(V)$ by substituting arbitrary $(w_1, \dots, w_p) \in V^p$ for $(e_1, \dots, e_p)$ in this expression. Whenever $w_1 + U, \dots, w_p + U$ are linearly independent in $V/U$, some $h \in \GL_n(\F_p)$ sends $e_j \mapsto w_j$ ($1 \le j \le p$) and fixes $U$ pointwise, so $\GL_n(\F_p)$-equivariance gives $f(\Psi(w_1, \dots, w_p;\, u_1, \dots, u_c)) = F_U(w_1, \dots, w_p)$. Both sides are multilinear (degree $1 \le p - 2$ in each $w_j$) and $\dim_{\F_p}(V/U) = n - c \ge p$, so Lemma~\ref{lem:ff-interp}(1) implies equality on all of $V^p$. Specializing $w_1 = \dots = w_p = v$ turns $\Psi$ into $\Phi(v;\, u_1, \dots, u_c)$ while killing every length-$p$ cyclic sum $p \cdot M_s(v, \dots, v;\, u_1, \dots, u_c) = 0$ in characteristic~$p$. Now fix $v \in V$. The polynomial $(u_1, \dots, u_c) \mapsto f(\Phi(v;\, u_1, \dots, u_c))$ has degree $d_\nu \le p - 2 = |k| - 2$ in each slot and vanishes on all linearly independent $c$-tuples, so Lemma~\ref{lem:ff-interp}(1) with $U = 0$ gives $f(K) = 0$.

Finally, $\Sym^b V / I_b$ has basis the $N$ monomials with every variable exponent $\le p - 1$, so $\A(V)/K \cong \Sym^a(\Sym^b V / I_b)$ has dimension $\binom{N + a - 1}{a}$, bounding $\operatorname{rank} f$.
\end{proof}

When $|k| \le ab$ and $n$ lies below the bounds of Theorem~\ref{thm:kernel}, the common-vector vanishing of Theorem~\ref{thm:reverse} can fail for $\GL_n(k)$-equivariant maps.

\begin{proposition}[Dickson-invariant exception over $\F_p$]\label{prop:dickson}
Let $p$ be an odd prime, $k = \F_p$, $V = \F_p^3$, $a = p - 1$, and $b = p$. There exists a $\GL_3(\F_p)$-equivariant linear map $f \colon A_{p-1,p}(V) \to B_{p-1,p}(V)$ such that $f(U_p) \neq 0$. This map factors through total multiplication $m \colon A_{p-1,p}(V) \to \Sym^{p(p-1)} V$ and is not injective.
\end{proposition}

\begin{proof}
For every $2$-dimensional subspace $H \subset V$ with $\F_p$-basis $(u, v)$, consider the binary Dickson invariant (compare~\cite[Theorem~1]{SamDickson})
\[
  D_H = \frac{u^{p^2} v - u v^{p^2}}{u^p v - u v^p}
      = \sum_{i=0}^p u^{i(p-1)} v^{(p-i)(p-1)} \in \Sym^{p(p-1)} H.
\]
Under any change of $\F_p$-basis $g \in \GL_2(\F_p)$ on $H$, Frobenius invariance $g_{rs}^{p^2} = g_{rs}^p = g_{rs}$ multiplies both $2 \times 2$ determinants $u^{p^2} v - u v^{p^2}$ and $u^p v - u v^p$ by $\det g \in \F_p^\times$, so $D_H$ depends only on $H$ and satisfies $g(D_H) = D_{g(H)}$ for all $g \in \GL_3(\F_p)$. Evaluating the sum at $\psi \in H^*$ gives $D_H(\psi) = 0$ if $\psi = 0$ and $D_H(\psi) = 1$ if $\psi \neq 0$ (as $(\psi(u)^{p-1}, \psi(v)^{p-1}) \in \{(1,0), (0,1), (1,1)\}$ contributes $1$, $1$, or $p + 1 \equiv 1 \pmod{p}$).

Let $m$ denote full multiplication into $\Sym^{ap} H$ ($a = p - 1$) on either plethysm. Sending $w_1 \cdots w_{ap} \in \Sym^{ap} H$ to $c_{a,p}^{-1}$ times the sum of $(\prod_{r \in I_1} w_r) \op \cdots \op (\prod_{r \in I_a} w_r)$ over all $c_{a,p} = (ap)!/(p!)^a$ ordered partitions of $\{1, \dots, ap\}$ into $a$ blocks of size~$p$ defines a natural right inverse $s_H \colon \Sym^{ap} H \to A_{a,p}(H)$ of $m$. Here $ap = p(p-1) < p^2$ implies $v_p((ap)!) = p - 1 = v_p((p!)^a)$, so $c_{a,p} \in \F_p^\times$. Since $\dim_{\F_p} H = 2$ and $a = p - 1 < p$, Theorem~\ref{thm:reverse} makes $\mu_H \colon B_{a,p}(H) \xrightarrow{\sim} A_{a,p}(H)$ a natural isomorphism, and $m \circ \mu_H = m$ follows directly from~\eqref{eq:mu-def}. Thus $j_H = \mu_H^{-1} \circ s_H \colon \Sym^{ap} H \to B_{a,p}(H)$ satisfies $m \circ j_H = \mathrm{id}_{\Sym^{ap} H}$.

Using the inclusion $\iota_{\ker\ell} \colon \ker\ell \hookrightarrow V$ for each projective point $[\ell] \in \mathbb{P}(V^*)(\F_p)$, define
\[
  f(P) = \sum_{[\ell] \in \mathbb{P}(V^*)(\F_p)} (m P)(\ell)\, B_{a,p}(\iota_{\ker\ell})\bigl(j_{\ker\ell}(D_{\ker\ell})\bigr) \qquad (P \in A_{a,p}(V)).
\]
Because $ap = p(p-1)$ is a multiple of $p - 1$, $(m P)(\lambda \ell) = \lambda^{p(p-1)} (m P)(\ell) = (m P)(\ell)$ for all $\lambda \in \F_p^\times$, so each summand is independent of the representative $\ell$. Under the contragredient action $(g \cdot \ell)(v) = \ell(g^{-1} v)$ of $g \in \GL_3(\F_p)$, one has $\ker(g \cdot \ell) = g(\ker\ell)$ and $(m(g \cdot P))(g \cdot \ell) = (m P)(\ell)$, so $g$ permutes the summands equivariantly and $f$ commutes with $\GL_3(\F_p)$.

To evaluate $f$ on $U_p = x^p \op (y^{p-1} z) \op (y^p)^{\op(p-3)}$, note $m(U_p) = x^p y^{p^2 - 2p - 1} z$. Let $\phi \in V^*$ send $x, y, z$ to~$1$. Then $\phi|_{\ker\ell} = 0$ if and only if $[\ell] = [\phi]$, where $(m U_p)(\phi) = 1$, so
\[
  \bigl(m(f(U_p))\bigr)(\phi) = \Bigl(\sum_{[\ell] \in \mathbb{P}(V^*)(\F_p)} (m U_p)(\ell)\Bigr) - 1.
\]
Writing $\ell = (\alpha, \beta, \gamma)$ in the dual basis, summands with $\alpha = 0$ vanish, while normalizing $\alpha = 1$ leaves $\sum_{\beta \in \F_p} \beta^{p^2 - 2p - 1} \sum_{\gamma \in \F_p} \gamma = 0$ because $p$ is odd and $\sum_{\gamma \in \F_p} \gamma = p(p-1)/2 \equiv 0 \pmod{p}$. Hence $(m(f(U_p)))(\phi) = -1 \neq 0$, so $f(U_p) \neq 0$. Finally, $f$ factors through $m$ and annihilates $x^p \op y^p \op (y^p)^{\op(p-3)} - (x^{p-1} y) \op (x y^{p-1}) \op (y^p)^{\op(p-3)} \neq 0$, so $f$ is not injective.
\end{proof}

\section{Finite matrix groups at fixed dimension and growing degree}\label{sec:finite-points}

We now hold $n = \dim_k V \ge 3$ and $a \ge 2$ fixed in positive characteristic $p > 0$ and let the inner degree $b$ vary, proving Theorem~\ref{thm:finite-field}, an explicit sufficient test over $k = \F_q$ (Theorem~\ref{thm:bound}), and Corollary~\ref{cor:gl3f3}.

Throughout the finite-field construction, let $k = \F_q$ ($q = p^f$), $V = k^n$, $G = \GL_n(k)$, and let $Z = \{\lambda I_n : \lambda \in k^\times\} \cong k^\times$ denote the center of $G$. Set
\[
  h = |G/Z| = |\PGL_n(\F_q)| = \frac{\prod_{i=0}^{n-1}(q^n - q^i)}{q - 1}.
\]
Crucially, we may extend the coefficient field to a finite extension $E/k$ (or to $\bar{k}$) while keeping the \emph{same finite group} $G = \GL_n(k)$. For any character $\chi \colon Z \to k^\times$, define the left $kG$-module
\[
  \begin{aligned}
    P_\chi &= \{u \colon G \to k \mid u(g z) = \chi(z)^{-1} u(g) \ \text{for all } g \in G,\ z \in Z\},\\
    (s \cdot u)(g) &= u(s^{-1} g).
  \end{aligned}
\]
Choosing coset representatives for $G/Z$ shows $\dim_k P_\chi = h$, and any central element $z_0 \in Z$ acts on $u \in P_\chi$ by $(z_0 \cdot u)(g) = u(z_0^{-1} g) = u(g z_0^{-1}) = \chi(z_0) u(g)$. Because $|Z| = q - 1$ is prime to $p$, averaging right translations against $\chi$ over $Z$ exhibits $P_\chi$ as a direct summand of the left regular module $kG$. Thus $P_\chi$ is projective, and since the finite group algebra $kG$ is symmetric, $P_\chi$ is also injective~\cite[Corollary~8.5.3]{WebbRepBook}. Moreover, every finite-dimensional $kG$-module $C$ on which $Z$ acts via $\chi$ embeds $kG$-equivariantly into $P_\chi^{\dim_k C}$ by $c \mapsto (g \mapsto \lambda_r(g^{-1} c))_{r=1}^{\dim_k C}$ for a $k$-basis $(\lambda_r)$ of $C^*$.

\begin{lemma}[Descent from finite scalar extensions]\label{lem:descent}
Let $k = \F_q$, $G = \GL_n(k)$, $P = P_\chi$ for a character $\chi \colon Z \to k^\times$, $C$ a finite-dimensional $kG$-module, $s \ge 0$, and $E/k$ a finite field extension.
\begin{enumerate}
\item If $(E \otimes_k P)^s$ is isomorphic to an $EG$-direct summand of $E \otimes_k C$, then $P^s$ is isomorphic to a $kG$-direct summand of $C$.
\item If $E \otimes_k C$ embeds as an $EG$-module into $(E \otimes_k P)^s$, then $C$ embeds as a $kG$-module into $P^s$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e = [E : k] \ge 1$. Restricting scalars from $EG$ to $kG$ identifies $E \otimes_k M$ with $M^e$ as a $kG$-module for every $kG$-module $M$. In~(1), $P^{se}$ is a $kG$-direct summand of $C^e$. Comparing multiplicities of each indecomposable $kG$-summand via the Krull--Schmidt theorem~\cite[Corollary~11.1.7]{WebbRepBook} and dividing by $e$ shows that $P^s$ is a $kG$-direct summand of $C$.

In~(2), restriction of scalars gives an injective $kG$-homomorphism $C^e \hookrightarrow P^{se}$. Passing to the socle---the sum of all simple $kG$-submodules, which is semisimple and commutes with finite direct sums---produces a $kG$-embedding $(\soc C)^e \hookrightarrow (\soc P)^{se}$. Dividing simple multiplicities by $e$ yields an injective $kG$-homomorphism $\varphi_0 \colon \soc C \hookrightarrow \soc(P^s) \subseteq P^s$. Since $P^s$ is an injective $kG$-module, $\varphi_0$ extends across $\soc C \subseteq C$ to a $kG$-homomorphism $\varphi \colon C \to P^s$. If $\ker \varphi$ were nonzero, it would contain a simple $kG$-submodule $S \subseteq \soc C \cap \ker \varphi = \ker \varphi_0 = 0$, a contradiction. Hence $\varphi$ is injective.
\end{proof}

We next formulate an orbit-interpolation bound for any graded $k$-algebra $R = \bigoplus_{j \ge 0} R_j$ with finite-dimensional graded pieces, embedded as a subalgebra of the polynomial ring $\mathrm{Pol}(X)$ of a finite-dimensional $k$-vector space $X$ equipped with a linear left $G$-action $(g, x) \mapsto g \bullet x$. The grading need not agree with ordinary polynomial degree. Under the induced left action $(s \cdot F)(x) = F(s^{-1} \bullet x)$ on polynomials, assume each $R_j$ is $G$-stable and $Z$ acts on $R_j$ by a character $\chi_j \colon Z \to k^\times$. Abbreviate $P_j = P_{\chi_j}$. Over $\bar{k}$, set $X_{\bar{k}} = X \otimes_k \bar{k}$ and $R_{j, \bar{k}} = R_j \otimes_k \bar{k} \subseteq \mathrm{Pol}(X_{\bar{k}})$. For $x \in X_{\bar{k}}$, evaluation along the $G$-orbit of $x$ defines an $\bar{k}G$-homomorphism
\[
  \ev_{j,x} \colon R_{j, \bar{k}} \longrightarrow \bar{k} \otimes_k P_j, \qquad \ev_{j,x}(F)(g) = F(g \bullet x) \quad (g \in G),
\]
because $\ev_{j,x}(s \cdot F)(g) = F(s^{-1} g \bullet x) = (s \cdot \ev_{j,x}(F))(g)$ and $\ev_{j,x}(F)(g z) = F(z \bullet (g \bullet x)) = (z^{-1} \cdot F)(g \bullet x) = \chi_j(z)^{-1} \ev_{j,x}(F)(g)$ for central $z \in Z$.

\begin{lemma}[Graded orbit interpolation]\label{lem:orbit-interp}
In the setting above, suppose there exist an integer $t \ge 1$ and a point $x_0 \in X_{\bar{k}}$ such that $\ev_{t, x_0} \colon R_{t, \bar{k}} \to \bar{k} \otimes_k P_t$ is surjective. Then for every integer $b \ge t$, the following conclusions hold over $k$.
\begin{enumerate}
\item $R_b$ contains $P_b^{\lceil \dim_k R_{b-t} / h \rceil}$ as a $kG$-direct summand.
\item $R_b$ embeds as a $kG$-module into $P_b^{\lfloor \dim_k R_{b+t} / h \rfloor}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix coset representatives $g_1, \dots, g_h \in G$ for $G/Z$, identifying each $\bar{k} \otimes_k P_j$ with $\bar{k}^h$ via $u \mapsto (u(g_1), \dots, u(g_h))$. Under this identification, the condition that $\ev_{t, x}$ has rank~$h$ is cut out by the nonvanishing of at least one $h \times h$ minor, so the set $U_{\mathrm{open}} \subseteq X_{\bar{k}}$ of points $x$ with $\ev_{t, x}$ surjective is Zariski-open and nonempty (as $x_0 \in U_{\mathrm{open}}$). Note also that if $F \in R_{m, \bar{k}}$ satisfies $F(g \bullet x) \neq 0$ for all $g \in G$, then for $H \in R_{t, \bar{k}}$ the product $F H \in R_{m+t, \bar{k}}$ evaluates at $g_r$ to $F(g_r \bullet x)\, \ev_{t,x}(H)(g_r)$, rescaling the $h$ coordinates by nonzero scalars.

For~(1), suppose points $x_1, \dots, x_j \in X_{\bar{k}}$ satisfy joint surjectivity of $(\ev_{b, x_1}, \dots, \ev_{b, x_j}) \colon R_{b, \bar{k}} \twoheadrightarrow (\bar{k} \otimes_k P_b)^j$ and $j h < \dim_k R_{b-t}$. Then the joint evaluation map $R_{b-t, \bar{k}} \to (\bar{k} \otimes_k P_{b-t})^j$ has positive nullity, yielding $0 \neq F \in R_{b-t, \bar{k}}$ vanishing on $G \bullet x_1, \dots, G \bullet x_j$. Because $\mathrm{Pol}(X_{\bar{k}})$ is a polynomial domain over the infinite field $\bar{k}$ and $G$ is finite, $\prod_{g \in G} (g^{-1} \cdot F)$ is a nonzero polynomial on $X_{\bar{k}}$, so there exists $x_{j+1} \in U_{\mathrm{open}}$ with $F(g \bullet x_{j+1}) \neq 0$ for all $g \in G$. Then $F R_{t, \bar{k}} \subseteq R_{b, \bar{k}}$ vanishes on the first $j$ orbits and surjects onto $\bar{k} \otimes_k P_b$ at $x_{j+1}$, extending joint surjectivity to $j + 1$ points. Iterating from $j = 0$ produces $s = \lceil \dim_k R_{b-t} / h \rceil$ points $x_1, \dots, x_s \in X_{\bar{k}}$ whose joint evaluation surjects onto $(\bar{k} \otimes_k P_b)^s$.

For~(2), any list $(y_1, \dots, y_m)$ in $X_{\bar{k}}$ whose joint evaluation in degree $b + t$ maps $R_{b+t, \bar{k}}$ onto $(\bar{k} \otimes_k P_{b+t})^m$ satisfies $m h \le \dim_k R_{b+t}$, hence $m \le \lfloor \dim_k R_{b+t} / h \rfloor$. Choose such a list $(y_1, \dots, y_m)$ of maximum cardinality $m$ (starting from the empty list $m = 0$). We claim $(\ev_{b, y_1}, \dots, \ev_{b, y_m}) \colon R_{b, \bar{k}} \to (\bar{k} \otimes_k P_b)^m$ is injective. Otherwise, picking $0 \neq K_0 \in R_{b, \bar{k}}$ in its kernel and choosing $y_{m+1} \in U_{\mathrm{open}}$ with $K_0(g \bullet y_{m+1}) \neq 0$ for all $g \in G$ makes $K_0 R_{t, \bar{k}} \subseteq R_{b+t, \bar{k}}$ vanish at $y_1, \dots, y_m$ and surject onto $\bar{k} \otimes_k P_{b+t}$ at $y_{m+1}$, giving a jointly surjective list of length $m + 1$ in degree $b + t$ and contradicting maximality of $m$.

In both~(1) and~(2), the coordinates of the finitely many selected points generate a finite extension $E/k$ inside $\bar{k}$ over which the same joint evaluation homomorphisms are defined, surjective (and hence split over $EG$ by projectivity of $E \otimes_k P_b$) in~(1), and injective into $(E \otimes_k P_b)^{\lfloor \dim_k R_{b+t} / h \rfloor}$ in~(2). Lemma~\ref{lem:descent} descends both conclusions to~$k$.
\end{proof}

Over $k = \F_q$ with $n \ge 3$ and $a \ge 2$, define the degree and dimension parameters
\[
  L = \sum_{i=1}^{n-1} (q^{n+1} - q^i - 1), \qquad t = \lceil L / a \rceil, \qquad d = \binom{n + a - 1}{a},
\]
and write
\[
  \begin{aligned}
    \alpha_j &= \dim_k A_{a,j}(V) = \binom{\binom{j + n - 1}{n - 1} + a - 1}{a},\\
    \beta_j &= \dim_k B_{a,j}(V) = \binom{j + d - 1}{d - 1}.
  \end{aligned}
\]

\begin{theorem}[Explicit sufficient inequalities over $\F_q$]\label{thm:bound}
Let $k = \F_q$ of characteristic $p > 0$, let $n \ge 3$ and $a \ge 2$, and set $V = k^n$. For every integer $b \ge t$, each of the following conditions suffices for the existence of a $\GL_n(k)$-equivariant $k$-linear injection $\A(V) \hookrightarrow \B(V)$.
\begin{align}
  \left\lceil \frac{\beta_{b-t}}{h} \right\rceil &\ge \alpha_b, \label{eq:simple-bound}\\[3pt]
  p > a \quad \text{and} \quad \left\lceil \frac{\beta_{b-t}}{h} \right\rceil &\ge \left\lfloor \frac{\alpha_{b+t}}{h} \right\rfloor. \label{eq:sharp-bound}
\end{align}
\end{theorem}

\begin{proof}
Identify $V$ with linear forms $X_0, \dots, X_{n-1}$ on the dual space $V^*$, where $G = \GL_n(k)$ acts contragrediently on $V^*$ by $(s \bullet \xi)(v) = \xi(s^{-1} v)$ (in dual coordinates, $s \bullet \xi = (s^{-1})^{\mathsf{T}} \xi$). Under $(s \cdot F)(\xi) = F(s^{-1} \bullet \xi)$, this induces the standard $G$-action on $\Sym(V) = \mathrm{Pol}(V^*)$. In particular, $z = \lambda I_n \in Z$ acts by $z \bullet \xi = \lambda^{-1} \xi$ on $V^*$ and hence by $\lambda^{\deg F}$ on degree-$\deg F$ polynomials, matching the scalar action $\chi_j(\lambda I_n) = \lambda^{aj}$ on both $A_{a,j}(V)$ and $B_{a,j}(V)$.

Let $E = \F_{q^{n+1}} \subseteq \bar{k}$, fix a field generator $\theta$ of $E$ over $k$, and consider $\ell = (1, \theta, \dots, \theta^{n-1}) \in V^* \otimes_k E$. Because $(g^{-1})^{\mathsf{T}} \in \GL_n(k)$ for every $g \in G$, the $n$ coordinates of any orbit vector $\xi = g \bullet \ell$ form a $k$-basis of the $n$-dimensional $k$-subspace $U = \langle 1, \theta, \dots, \theta^{n-1} \rangle_k \subset E$. In particular $\xi_0 \neq 0$. If $g \bullet \ell = c \ell$ for some $c \in \bar{k}^\times$, comparing first coordinates gives $c \in U\setminus\{0\} \subseteq E^\times$, and spanning of $U$ gives $c U = U$, making $U$ a vector space over $k(c) \subseteq E$. Then $[k(c) : k]$ divides both $\dim_k U = n$ and $[E : k] = n + 1$, forcing $[k(c) : k] = 1$, $c \in k^\times$, and $(g^{-1})^{\mathsf{T}} = c I_n$ by $k$-linear independence of $1, \theta, \dots, \theta^{n-1}$, so $g \in Z$.

For $1 \le i \le n - 1$, put $U_i = \langle 1, \theta, \dots, \theta^{i-1} \rangle_k \subset E$, and form the homogeneous degree-$L$ polynomial
\[
  S(X_0, \dots, X_{n-1}) = \prod_{i=1}^{n-1}\ \prod_{c \in E \setminus (U_i \cup \{\theta^i\})} (X_i - c X_0) \in \Sym^L(V \otimes_k E).
\]
Clearly $S(\ell) \neq 0$. For $g \in G \setminus Z$, set $\xi = g \bullet \ell$. Since $\xi_0^{-1} \xi \neq \ell$, let $i \in \{1, \dots, n-1\}$ be the least index where $\eta_i \coloneqq \xi_0^{-1} \xi_i$ differs from $\theta^i$. Then $\xi_r = \xi_0 \theta^r$ for $0 \le r < i$, so $\eta_i \notin U_i$ (otherwise $\xi_i = \xi_0 \eta_i$ would be a $k$-linear combination of $\xi_0, \dots, \xi_{i-1}$, contradicting $k$-linear independence of the coordinates of $\xi$). Thus $\eta_i \in E \setminus (U_i \cup \{\theta^i\})$, and the factor $X_i - \eta_i X_0$ kills $\xi$. Multiplying by $X_0^{at - L}$ gives $F_0 = X_0^{at - L} S \in \Sym^{at}(V \otimes_k E)$ with $F_0(\ell) \neq 0$ and $F_0(g \bullet \ell) = 0$ for all $g \in G \setminus Z$. Hence the translates of $F_0$ by one representative of each coset in $G/Z$ evaluate on $G \bullet \ell$ to a basis of $\bar{k} \otimes_k P_{\chi_t}$.

First take $X = (\Sym^a V)^*$ and $R_j = B_{a,j}(V) = \Sym^j(\Sym^a V) = \mathrm{Pol}_j(X)$. The Veronese map $\nu_a \colon V_{\bar{k}}^* \to X_{\bar{k}}$ defined by $\nu_a(\xi)(v_1 \cdots v_a) = \xi(v_1) \cdots \xi(v_a)$ is $G$-equivariant, and restricting $R_{t, \bar{k}}$ along $\nu_a$ induces total multiplication $\Sym^t(\Sym^a V_{\bar{k}}) \to \Sym^{at}(V_{\bar{k}})$, which is surjective in every characteristic because every monomial of degree $at$ factors into $t$ monomials of degree~$a$. Thus $\ev_{t, \nu_a(\ell)}$ maps $B_{a,t}(V_{\bar{k}})$ onto $\bar{k} \otimes_k P_{\chi_t}$. Lemma~\ref{lem:orbit-interp}(1) embeds $P_{\chi_b}^{\lceil \beta_{b-t}/h \rceil}$ into $\B(V)$ over~$k$. Since $Z$ acts on $\A(V)$ by the same character $\chi_b$, the universal embedding $\A(V) \hookrightarrow P_{\chi_b}^{\alpha_b}$ proves~\eqref{eq:simple-bound}.

Next suppose $p > a$, so $a! \in k^\times$. Let $X' = (V^*)^a$ with diagonal contragredient $G$-action, so $\mathrm{Pol}(X') = (\Sym V)^{\otimes a}$, and take the graded subalgebra $R'_j = \Gamma^a(\Sym^j V) \subseteq (\Sym^j V)^{\otimes a}$, which is $kG$-isomorphic to $A_{a,j}(V)$ via $\Av_a$ by Lemma~\ref{lem:duality}(2). For $w_1 \op \cdots \op w_a \in A_{a,t}(V_{\bar{k}})$, evaluating $\Av_a(w_1 \op \cdots \op w_a)$ at $(g\bullet\ell,\dots,g\bullet\ell)$ gives $(w_1 \cdots w_a)(g \bullet \ell)$. Since products of $a$ degree-$t$ monomials span $\Sym^{at}(V_{\bar{k}})$, $\ev_{t, (\ell, \dots, \ell)}$ is surjective onto $\bar{k} \otimes_k P_{\chi_t}$. Lemma~\ref{lem:orbit-interp}(2) therefore embeds $\A(V) \cong R'_b$ into $P_{\chi_b}^{\lfloor \alpha_{b+t}/h \rfloor}$, which composes with $P_{\chi_b}^{\lceil \beta_{b-t}/h \rceil} \hookrightarrow \B(V)$ whenever~\eqref{eq:sharp-bound} holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-field}]
Clearly $(2) \Rightarrow (3) \Rightarrow (4)$. If $k$ is infinite and $b > r$, then $|k| = \infty > ab$, so any $\GL_n(k)$-equivariant map $f \colon \A(V) \to \B(V)$ is rationally $\GL_V$-equivariant by Proposition~\ref{prop:equivariance-compare}(2). Since $r = p^e$ ($e \ge 1$) satisfies $2 \le a \le r < b$ and $n \ge 3$, Corollary~\ref{cor:power} gives $f(U_r) = 0$ with $U_r \neq 0$, ruling out~(4). Thus $(4) \Rightarrow (1)$.

Finally assume~(1), so $k = \F_q$. As polynomials in $b$, $\beta_{b-t} = \binom{b - t + d - 1}{d - 1}$ has degree $d - 1$ with leading coefficient $1/(d-1)!$, while $\alpha_b = \binom{\binom{b + n - 1}{n - 1} + a - 1}{a}$ has degree $a(n - 1)$ with positive leading coefficient. Among the $d = \binom{n + a - 1}{a}$ degree-$a$ monomials in $x_1, \dots, x_n$ there are $x_1^a$, the $a(n - 1)$ monomials $x_1^{a-j} x_i^j$ ($2 \le i \le n$, $1 \le j \le a$), and---because $n \ge 3$ and $a \ge 2$---the additional monomial $x_1^{a-2} x_2 x_3$. Hence $d \ge a(n - 1) + 2$, so $d - 1 > a(n - 1)$. Consequently $\beta_{b-t} / h$ eventually exceeds $\alpha_b$, and~\eqref{eq:simple-bound} in Theorem~\ref{thm:bound} gives~(2).
\end{proof}

\begin{remark}[Vanishing of the degree gap for $n = 2$ or $a = 1$]\label{rem:degree-gap}
When $n = 2$, $d - 1 = (a+1) - 1 = a = a(n-1)$, and when $a = 1$, $d - 1 = n - 1 = a(n-1)$, so the strict polynomial growth advantage $\deg_b \beta_{b-t} > \deg_b \alpha_b$ begins precisely at $n \ge 3$ and $a \ge 2$. Note also that Condition~\eqref{eq:sharp-bound} uses $p > a$ because the coinvariant spaces $\bigoplus_j \Sym^a(\Sym^j V)$ are identified with the polynomial subalgebra $\bigoplus_j \Gamma^a(\Sym^j V) \subseteq \mathrm{Pol}((V^*)^a)$ via $\Av_a$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:gl3f3}]
Here $k = \F_3$, $n = 3$, $q = p = 3$, and $a = 2 < p$. The parameters of Theorem~\ref{thm:bound} are $h = (27 - 1)(27 - 3)(27 - 9)/2 = 5\,616$, $L = (81 - 4) + (81 - 10) = 148$, $t = \lceil 148/2 \rceil = 74$, and $d = \binom{4}{2} = 6$. At $b = 245$,
\[
  \beta_{171} = \binom{176}{5} = 1\,328\,902\,960 > 1\,318\,950\,480 = \binom{\binom{321}{2} + 1}{2} = \alpha_{319},
\]
with $\lceil \beta_{171}/5616 \rceil = 236\,629 > 234\,855 = \lfloor \alpha_{319}/5616 \rfloor$. For every $b \ge 245$, advancing $b \mapsto b + 1$ multiplies $\beta_{b-74} = \binom{b-69}{5}$ by $\frac{b-68}{b-73} = 1 + \frac{5}{b-73}$. Writing $M_s = \binom{s+2}{2}$, so $\alpha_s = M_s(M_s + 1)/2$ and $\frac{M_{s+1}+1}{M_s+1} < \frac{M_{s+1}}{M_s} = 1 + \frac{2}{s+1}$, we have
\[
  \frac{\alpha_{b+75}}{\alpha_{b+74}} < \left(1 + \frac{2}{b+75}\right)^2 = 1 + \frac{4(b+76)}{(b+75)^2} < 1 + \frac{4}{b+71} < 1 + \frac{5}{b-73},
\]
since $(b+75)^2 - (b+76)(b+71) = 3b + 229 > 0$ and $5(b+71) - 4(b-73) = b + 647 > 0$. By induction, $\beta_{b-74} > \alpha_{b+74}$ for all $b \ge 245$, so~\eqref{eq:sharp-bound} holds throughout $b \ge 245$.
\end{proof}

\section{Set partitions and rational section denominators}\label{sec:partitions-denom}

When $n \ge ab$, fix $ab$ distinct basis vectors $e_1, \dots, e_{ab}$ of $V$ and consider the multilinear weight $\mathbf{1}_{ab} = (1, \dots, 1, 0, \dots, 0)$. The $\mathbf{1}_{ab}$-weight space of $\A(V)$ is the $\Sn_{ab}$-permutation module on unordered partitions $R = \{R_1, \dots, R_a\}$ of $\{1, \dots, ab\}$ into $a$ rows of size~$b$, and that of $\B(V)$ is the $\Sn_{ab}$-permutation module on unordered partitions $C = \{C_1, \dots, C_b\}$ into $b$ columns of size~$a$. Define the Black--List transversality matrix~\cite[p.~111]{BlackList1989} by $M_{R,C} = 1$ if $|R_i \cap C_j| = 1$ for all $1 \le i \le a$ and $1 \le j \le b$, and $M_{R,C} = 0$ otherwise.

\begin{proposition}[Set-partition injection and nonsplitting]\label{prop:sets}
Let $a \ge 2$ and $b \ge 1$ be integers, and put $\hcut = \max\{a, (a-1)^2\}$.
\begin{enumerate}
\item Whenever $b \ge (a-1)^2$ and $k$ is a field of characteristic zero or $p > \hcut$ (in particular, in the modular range $b \ge p > \hcut$), the transpose $M^{\mathsf{T}}$ defines an injective $k\Sn_{ab}$-homomorphism from the row-partition module into the column-partition module.
\item In characteristic $p$ with $2 \le a < p \le b$, the row-partition module is never isomorphic to a $k\Sn_{ab}$-direct summand of the column-partition module~\cite[p.~16]{Giannelli2014}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), $\mu_{a,b,V}$ preserves the direct-sum decomposition into torus weight spaces, so Theorem~\ref{thm:onto}(1) makes its restriction to weight $\mathbf{1}_{ab}$ surjective for $n \ge ab$. In~\eqref{eq:mu-def}, an input column partition $C$ produces a multilinear row partition $R$ if and only if $R$ and $C$ are transverse, in which case each of the $a!$ orderings of the $a$ rows of $R$ determines a unique choice of $(\sigma_1, \dots, \sigma_b) \in \Sn_a^b$. Thus $\mu_{a,b,V}|_{\mathbf{1}_{ab}}$ has matrix $(a!)^{1-b} M$ in the partition bases. Full row rank of $M$ implies injectivity of $M^{\mathsf{T}}$, which is $\Sn_{ab}$-equivariant because $\Sn_{ab}$ permutes both partition bases orthogonally.

For~(2), we give a cyclic-group proof of the nonsplitting result of Giannelli~\cite[p.~16]{Giannelli2014}, also stated in~\cite[Proposition~4.2.11]{GiannelliThesis}. Fix a row partition $R^{(0)}$ and let $\tau \in \Sn_{ab}$ be a $p$-cycle permuting $p$ labels inside one row of $R^{(0)}$ (using $b \ge p$) and fixing the remaining $ab - p$ labels. Put $H = \langle \tau \rangle \cong C_p$. Since $\tau(R^{(0)}) = R^{(0)}$, $k R^{(0)}$ is a trivial $1$-dimensional $kH$-direct summand of the row-partition module. Conversely, if $\tau$ fixed a column partition $C$, any column $C_j \in C$ meeting $\operatorname{supp}(\tau)$ could not satisfy $\tau(C_j) = C_j$ (as $|C_j| = a < p$), so $C_j, \tau(C_j), \dots, \tau^{p-1}(C_j)$ would be $p$ pairwise disjoint columns in $C$. None of these columns could contain a point fixed by $\tau$, forcing all $p a > p$ of their labels into $\operatorname{supp}(\tau)$, which is impossible. Thus $H$ acts freely on the column partitions, making the column-partition module free over $kH$. Because the augmentation $kH \twoheadrightarrow k$ vanishes on $(kH)^H = k \sum_{g \in H} g$ in characteristic~$p$, the trivial $kH$-module $k$ is not projective and cannot be a direct summand of a free $kH$-module.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:denom}]
Assume $n\ge3$, as both assertions are vacuous otherwise. Let $g = D\sigma \colon \A(V_{\Z}) \to \B(V_{\Z})$ and let $p$ be a prime with $2 \le a < p \le b$. Put $e = \lfloor \log_p b \rfloor \ge 1$ and $q = p^e$, so $2 \le a < p \le q \le b$. Over $\Q$, $\sigma$ commutes with $\GL_n(\Q)$, hence preserves exact torus weights and commutes with the integer-entry operators $E_1$ (the $t^1$-coefficient of $\tau_t \colon x \mapsto x + t z$) and $L$ ($z \mapsto y$). Because $\A(V_{\Z})$ and $\B(V_{\Z})$ are torsion-free, $g$ satisfies the same identities over $\Z$, and reduction modulo~$q$ yields a $(\Z/q\Z)$-linear map $\bar{g} \colon \A(V_{\Z/q\Z}) \to \B(V_{\Z/q\Z})$ preserving weights and commuting with $E_1$ and $L$. Moreover, $\gcd(a!, q) = 1$ since $a < p$, so $\mu_{a,b,-}$ is defined over $\Z/q\Z$ and satisfies $\bar{\mu} \circ \bar{g} = \bar{D}\, \mathrm{id}$.

For~\eqref{eq:denom-dim3}, consider $\bar{U}_q \in \A(V_{\Z/q\Z})$ from~\eqref{eq:marker}. Since $\binom{q}{1} = q \equiv 0 \pmod{q}$, we have $E_1(\bar{U}_q) = 0$ in $\A(V_{\Z/q\Z})$ without invoking Frobenius modulo~$q$, and hence $E_1(\bar{g}(\bar{U}_q)) = 0$. In any basis monomial $M$ of $\B(V_{\Z/q\Z})$ of weight $(q, ab - q - 1, 1, 0, \dots, 0)$ whose unique $z$-bearing column is $x^i y^{a-1-i} z$ with $1 \le i \le a - 1$, replacing that column by $x^{i-1} y^{a-1-i} z^2$ gives a basis monomial of $E_1(M)$ having $M$ as its unique predecessor and multiplier $i$. Because $1 \le i < p$, $i$ is a unit in $\Z/q\Z$, so the coefficient of $M$ in $\bar{g}(\bar{U}_q)$ vanishes modulo~$q$. Every surviving basis monomial in $\bar{g}(\bar{U}_q)$ therefore has the form $(y^{a-1} z) \op M_0$ where $M_0$ is a multiset of $b - 1$ columns in $\{x, y\}$. If $b > q$, then $L(\bar{U}_q) = 0$ gives $L(\bar{g}(\bar{U}_q)) = 0$. Since $L$ sends distinct basis elements $(y^{a-1} z) \op M_0$ bijectively to distinct basis elements $y^a \op M_0$ of the free $(\Z/q\Z)$-module $\B(V_{\Z/q\Z})$, $\bar{g}(\bar{U}_q) = 0$, so $\bar{D}\, \bar{U}_q = \bar{\mu}(\bar{g}(\bar{U}_q)) = 0$ and $q \mid D$. If $b = q$, then in every surviving monomial $(y^{a-1} z) \op M_0$ of $\bar{g}(\bar{U}_q)$, the column $y^{a-1} z$ contains no $x$. Because each output row in~\eqref{eq:mu-def} takes one letter from each of the $q$ columns, no term in the expansion of $\bar{\mu}((y^{a-1} z) \op M_0)$ can contain the row $x^q$ occurring in $\bar{U}_q = x^q \op (y^{q-1} z) \op Y^{\op(a-2)}$. Comparing coefficients of the basis element $\bar{U}_q$ in $\bar{\mu}(\bar{g}(\bar{U}_q)) = \bar{D}\, \bar{U}_q$ again yields $\bar{D} \equiv 0 \pmod{q}$, proving~\eqref{eq:denom-dim3}.

Now assume $n \ge ab$ and fix a multilinear row partition $R = \{R_1, \dots, R_a\}$ in weight $\mathbf{1}_{ab}$. The subgroup $\Sn_{R_1} \times \cdots \times \Sn_{R_a} \le \Sn_{ab} \le \GL_n(\Z)$ fixes $R$ and acts transitively on the $(b!)^{a-1}$ column partitions $C$ transverse to $R$ (by matching $R_2, \dots, R_a$ independently to $R_1$). Hence all transverse column partitions share a single integer coefficient $c \in \Z$ in $g(R) \in \B(V_{\Z})$. Evaluating the $R$-coefficient of $D \cdot R = \mu(g(R))$ via Proposition~\ref{prop:sets} gives $D = (a!)^{1-b} (b!)^{a-1} c$, or $(a!)^{b-1} D = (b!)^{a-1} c$. Since $p > a$ implies $v_p(a!) = 0$, taking $p$-adic valuations yields $v_p(D) = (a-1)\, v_p(b!) + v_p(c) \ge (a-1)\, v_p(b!)$, proving~\eqref{eq:denom-dimab}.
\end{proof}

\begin{proposition}[Existence of rational equivariant sections over $\Q$]\label{prop:rational-section}
For every $n \ge 0$, $a \ge 2$, and $b \ge (a-1)^2$, the canonical surjection $\mu_{a,b,\Q^n}$ from $\B(\Q^n)$ onto $\A(\Q^n)$ admits a $\GL_n(\Q)$-equivariant (and hence rationally $\GL_n$-equivariant) linear right inverse over $\Q$.
\end{proposition}

\begin{proof}
Endow $W = (\Q^n)^{\otimes ab}$ with the positive-definite rational inner product in which pure word tensors in the standard basis of $\Q^n$ are orthonormal, so $(T^{\otimes ab})^* = (T^{\mathsf{T}})^{\otimes ab}$ for every $T \in \End_{\Q}(\Q^n)$. Indexing the $ab$ tensor slots as $b$ blocks of size~$a$ and averaging over $\Sn_a^b \rtimes \Sn_b$ embeds $\B(\Q^n)$ $\End_{\Q}(\Q^n)$-equivariantly onto an invariant subspace of $W$, inducing a positive-definite inner product on $\B(\Q^n)$ satisfying $\B(T)^* = \B(T^{\mathsf{T}})$. By naturality of $\mu = \mu_{a,b,\Q^n}$ for linear maps, $\ker \mu$ is stable under $\B(g^{\mathsf{T}}) = \B(g)^*$ for every $g \in \GL_n(\Q)$, so $(\ker \mu)^\perp$ is $\GL_n(\Q)$-stable. Positive definiteness over $\Q$ gives $\B(\Q^n) = \ker \mu \oplus (\ker \mu)^\perp$, and Theorem~\ref{thm:onto}(1) makes $\mu|_{(\ker \mu)^\perp} \colon (\ker \mu)^\perp \xrightarrow{\sim} \A(\Q^n)$ a $\GL_n(\Q)$-equivariant isomorphism whose inverse is the desired section. Rational $\GL_n$-equivariance follows from Proposition~\ref{prop:equivariance-compare}(2).
\end{proof}

\section{Verification, reproducibility, and open problems}\label{sec:checks}

At the boundary $b = 3$ for $V = \F_3^3$ and $a = 2$ (complementing the $b \ge 245$ existence range of Corollary~\ref{cor:gl3f3}), finite linear algebra over $\F_3$ settles point-equivariant maps completely.

\begin{proposition}[Complete rank distribution for $\GL_3(\F_3)$ at $(a,b) = (2,3)$]\label{prop:gl3f3-b3}
For $V = \F_3^3$, $\dim_{\F_3} \Sym^2(\Sym^3 V) = 55$, $\dim_{\F_3} \Sym^3(\Sym^2 V) = 56$, and the intertwiner space $\Hom_{\F_3 \GL_3(\F_3)}(\Sym^2(\Sym^3 V), \Sym^3(\Sym^2 V))$ has dimension~$3$. Its $27$ maps have the rank distribution in Table~\ref{tab:hom-ranks}. In particular, the maximum rank is $40 < 55$, so no $\GL_3(\F_3)$-equivariant injection exists at $b = 3$.
\end{proposition}

\begin{proof}
An exact calculation over $\F_3$ gives the result. To specify the computation, order inner monomials by exponent triples and represent an outer monomial by a sorted list of triples, allowing repeats. A permutation permutes the coordinates in each triple. For a shear $x\mapsto x+y$, replace each $(i,j,k)$ independently by $(i-r,j+r,k)$ for $0\le r\le i$ with coefficient $\binom{i}{r}$. Multiply the coefficients, sort the resulting list and sum coefficients of equal lists modulo~$3$. This gives the columns of the action matrices $X_g$ on the source and $Y_g$ on the target. For each generator and pair $(v,u)$ of target and source indices, form the equation
\[
   \sum_w (X_g)_{wu} f_{vw}-\sum_w (Y_g)_{vw} f_{wu}=0.
\]
Row-reduce with arithmetic modulo $3$, assign all field values to the free entries, and row-reduce each resulting $56\times55$ map to count its pivots. Two implementations give the following checks.
\begin{enumerate}
\item \emph{Full generator system.} Relative to the $55$-element monomial basis of $\Sym^2(\Sym^3 V)$ and the $56$-element monomial basis of $\Sym^3(\Sym^2 V)$, any linear map has $55 \times 56 = 3\,080$ entries in $\F_3$. The group $\GL_3(\F_3)$ is generated by the transposition swapping $x \leftrightarrow y$ (supplying determinant $-1$), the $3$-cycle $(x\, y\, z)$, and the elementary shear $x \mapsto x + y$ (whose $\Sn_3$-conjugates and their powers yield all elementary transvections, generating $\SL_3(\F_3)$). Imposing $f \circ g = g \circ f$ on these three generators produces $3 \times 3\,080 = 9\,240$ homogeneous linear equations over $\F_3$. Exact bit-masked Gaussian elimination over $\F_3$ finds $3\,077$ pivots and nullity $3\,080 - 3\,077 = 3$. Back-substituting all $3^3 = 27$ parameter triples, verifying all $9\,240$ equations on each reconstructed $56 \times 55$ matrix, and computing exact $\F_3$-ranks yields Table~\ref{tab:hom-ranks}.
\item \emph{Symmetry-reduced system.} Diagonal sign matrices $\mathrm{diag}(\pm 1, \pm 1, \pm 1) \in \GL_3(\F_3)$ restrict nonzero matrix entries to pairs of monomials with matching componentwise exponent parity modulo~$2$, and simultaneous $\Sn_3$-permutations reduce the unknowns to $150$ orbit variables subject to $1\,546$ equations from $x \mapsto x + z$. Exact elimination again gives nullity~$3$ (with subspace dimension~$2$ both for exact torus-weight-preserving maps and for maps killing $K$), and every one of the $27$ solutions was independently checked for commutation with $y \mapsto y - x$ and transpose-rank equality, reproducing Table~\ref{tab:hom-ranks}. \qedhere
\end{enumerate}
\end{proof}

\begin{table}[htbp]
\centering
\caption{Full-rank modular sanity checks for $\mu_{a,b,\F_p^3}$ (left) and rank histogram of the $27$ maps in $\Hom_{\F_3 \GL_3(\F_3)}(\Sym^2(\Sym^3 \F_3^3), \Sym^3(\Sym^2 \F_3^3))$ (right).}\label{tab:hom-ranks}
\begin{tabular}{@{}rrrrrr@{\qquad}rr@{}}
\toprule
$a$ & $b$ & $p$ & $\dim \B$ & $\operatorname{rank}\mu$ & $\dim \A$ & $\operatorname{rank} f$ & count \\
\midrule
2 & 3 & 3 & 56 & 55 & 55 & 0, 1 & 1, 2 \\
2 & 5 & 3 & 252 & 231 & 231 & 12, 13 & 2, 4 \\
3 & 4 & 5 & 715 & 680 & 680 & 27, 28 & 2, 4 \\
3 & 5 & 5 & 2002 & 1771 & 1771 & 39, 40 & 4, 8 \\
3 & 6 & 5 & 5005 & 4060 & 4060 & total & 27 \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducibility and auxiliary checks}
The auxiliary calculations use exact integer and modular arithmetic.
\begin{enumerate}
\item \emph{Multiplication and markers.} Sparse elimination in the labelled tensor formula~\eqref{eq:mu-def} gives the five ranks in Table~\ref{tab:hom-ranks}. Four rows have $p\le b$. The row $(3,4,5)$ tests $b=(a-1)^2<p$. In weight $(q,ab-q-1,1)$ the joint nullities on source and target of $E_1,\ldots,E_{q-1}$, with $L$ appended \emph{only when $b>q$}, are $(1,0)$ for
\[
 \begin{gathered}
 (a,b,p,q)=(2,3,3,3),(2,4,3,3),(2,6,3,3),\\
 (3,5,5,5),(3,6,5,5),(4,5,5,5),(4,6,5,5),\\
 (3,5,2,4),(4,5,2,4).
 \end{gathered}
\]
At $(3,3,3,3)$ and $(3,4,2,4)$ these pairs are $(1,1)$ and $(2,1)$, respectively. Further checks test the marker calculation modulo~$9$ for $a=2$ and $b=9,10$, give rank~$10$ for the $10\times15$ transversality matrix over $\F_3$ at $(a,b)=(2,3)$, and recover $(m(f(U_p)))(\phi)=-1$ for $p=3,5,7$.
\item \emph{Projective-orbit separators and threshold arithmetic.} Exact finite-field arithmetic over $\F_{p^{n+1}}$ verifies full projective orbit size $h$, exact isolation of $[\ell]$ by the degree-$L$ separator $S(X)$, and failure of separation upon deleting the particular factor $X_{n-1}-(\theta^{n-1}+1)X_0$ for $(n, q, a) \in \{(3,2,2), (3,3,2), (2,3,2)\}$, as well as the transition from $(\lceil \beta_{170}/h \rceil, \lfloor \alpha_{318}/h \rfloor) = (229\,906, 231\,938)$ at $b = 244$ to $(236\,629, 234\,855)$ at $b = 245$ in Corollary~\ref{cor:gl3f3}. These arithmetic checks do not construct the large map at $b = 245$, whose existence follows from Theorem~\ref{thm:bound}.
\end{enumerate}

\subsection*{Open problems and limits of scope}
For $V=\F_3^3$ and $a=2$, this paper excludes point-equivariant embeddings at $b=3$ and proves existence for every $b\ge245$. We leave each degree $4\le b\le244$ unclassified. Failure of~\eqref{eq:sharp-bound} at $244$ gives no obstruction. We do not determine the optimal stabilization degree for multiplication or whether the characteristic cutoff in Theorem~\ref{thm:onto} can be relaxed for primes $a<p\le(a-1)^2$.

The general characteristic-zero conjecture also lies beyond these results. For context, the small-order literature includes Thrall~\cite{Thrall1942} and Dent and Siemons~\cite[pp.~236--237]{DentSiemons2000}. For McKay's propagation theorem~\cite{McKay2008} see~\cite[Theorem~1.3]{Ikenmeyer2015}. Cheung, Ikenmeyer and Mkrtchyan prove the fifth case~\cite[Theorems~5 and~6(a), arXiv version]{CheungIkenmeyerMkrtchyan2017}. OpenAI reports the sixth~\cite[Theorem~1.1]{OpenAISixth2026} and Peng the seventh through ninth~\cite[Theorem~1.3]{Peng2026}. For fixed dimension over $\C$, Peng~\cite[Theorem~1.1]{PengFixed} reports the comparison for all sufficiently large $a$ and all $b\ge a$. Liu~\cite[Theorem~A and Table~1]{LiuFive} gives a conditional reduction of the uniform asymptotic comparison. These results concern multiplicities in characteristic zero. Our finite-group comparison fixes both $a$ and the dimension in positive characteristic.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}